\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,fancyhdr,xcolor}
\usepackage[unicode,colorlinks=true,allcolors=teal]{hyperref}
\definecolor{sea}{HTML}{006962}
\definecolor{ink}{HTML}{152F47}
\hypersetup{pdftitle={Algebraic independence of p-adic elliptic logarithms and Bernardi heights},pdfauthor={Stefan Larus Stefansson (research coordinator)},pdfsubject={AI-assisted research preprint. Proposed proof awaiting independent human review.},linkcolor=sea,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\newtheorem{claim}{Proposed theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\F}{\mathbb F}
\newcommand{\G}{\mathbb G}
\newcommand{\cH}{\mathcal H}\newcommand{\cB}{\mathcal B}

\newcommand{\cD}{\mathcal D}\newcommand{\cM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\newcommand{\tr}{\mathrm{t}}
\newcommand{\llog}{\log^+}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\DeclareMathOperator{\Sym}{Sym}\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\adj}{adj}\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rd}{rd}\DeclareMathOperator{\diag}{diag}
\numberwithin{equation}{section}
\newcommand{\TP}{\mathrm{TP}}
\newcommand{\cost}{\mathfrak p}
\newcommand{\pin}{0a7d702ba75db81ba09de7600adeefcd637588c1}
\title{Algebraic independence of \(p\)-adic elliptic\\logarithms and Bernardi heights}
\author{Stefan Larus Stefansson\\[-1pt]{\small\itshape Research coordinator}}
\date{\small AI-assisted research preprint \enspace\textperiodcentered\enspace 18 December 2026}
\begin{document}
\thispagestyle{plain}
\makeatletter
\begin{center}
{\LARGE\bfseries\color{ink}\@title\par}
\vspace{7pt}
{\large\@author\par}
\vspace{3pt}
{\color{sea}\@date\par}
\end{center}
\makeatother
\begin{abstract}
Let \(E/\Q\) be an elliptic curve and let \(P_1,\ldots,P_r\) be rational points independent modulo torsion, with \(r\ge1\). We propose a proof of joint algebraic independence over \(\overline\Q\) of their first- and second-kind \(p\)-adic elliptic logarithms in a fixed algebraic frame and the upper-triangular entries of their polarized Bernardi height matrix. The argument treats every good prime \(p\ge5\), ordinary or supersingular, and good reduction at \(3\) with \(3\mid a_3(E)\). We adapt the ordinary construction of Fan and Wan by controlling a moving torsion section without a unit-root splitting. A polynomial correction places the interpolation samples in a fixed rational hyperplane. We also give a direct determinant argument for nondegeneracy on the kernel of the elliptic logarithm that avoids this correction.
\end{abstract}

\section{Statement and strategy}\label{sec:start}

Let \(E/\Q\) be an elliptic curve and \(p\) a good prime with \(p\ge5\), or \(p=3\) and \(3\mid a_3(E)\). Here $a_3(E)$ denotes the trace of Frobenius. The three traces $0,\pm3$ allowed at $3$ are all supersingular \cite[Theorem~14.2]{SS}. Use a minimal invariant differential \(\omega\), its elliptic logarithm \(\log_E\), the Bernardi quadratic height \(h_B\) in the convention of \cite[\S4]{SW}, and \(\log_p p=0\).
Let $P_1,\ldots,P_r$ be rational points independent modulo torsion, $r\ge1$. Write
\[
 z_i=\log_E P_i,\qquad H_{ij}=(h_B(P_i+P_j)-h_B(P_i)-h_B(P_j))/2.
\]
The short model, the parameter $s$ and the second-kind primitive $\zeta$ are specified in Section~\ref{sec:marked}. Take one sufficiently divisible $M$ as in Section~\ref{mark}.
\begin{claim}\label{main}
For this fixed curve and prime the entries
\[
 (q_i,t_i)_{1\le i\le r},\quad (g_{ij})_{1\le i\le j\le r},\qquad
 \begin{aligned}
 q_i&=Mz_i,\qquad t_i=\zeta(q_i)-1/s([M]P_i),\\
 g_{ij}&=M^2H_{ij}+\delta q_iq_j+t_iq_j
 \end{aligned}
\]
are jointly algebraically independent over $\overline\Q$ inside $\C_p$.
\end{claim}
In particular $(z_i,t_i,H_{ij})$ with each upper entry once are independent by a triangular change. For a single nontorsion point $P$, this gives joint algebraic independence of $\log_E(P),t_1,h_B(P)$.

For $r\ge2$ put $u_i=z_i/z_1$, $f_i=e_i-u_i e_1$ for $i>1$, and $B_{ij}=f_i^\tr H f_j$. Here $z_1\ne0$ since the logarithm is injective on a subgroup of finite index. The change of basis $e_1,f_2,\dots,f_r$ acts invertibly on symmetric matrices over the logarithm field. It follows that $B_{22}\ne0$ and
\[
 (u_i)_{i>1},\quad (B_{ij}/B_{22})_{2\le i\le j\le r,\ (i,j)\ne(2,2)}
\]
are independent. Indeed the full birational list also retains $z_1,B_{22},(t_i)_i,H_{11}$ and $(e_1^\tr Hf_i)_{i>1}$. It recovers $z$ and then the whole symmetric matrix by the inverse basis change. In rank three this gives four independent numbers. The strict block $B$ is nonsingular since its determinant is a nonzero polynomial in its entries. With $z=(z_i)_i$ the basis change gives
\[
 S=z^\tr\adj(H)z=z_1^2\det B\ne0 .
\]
For $r=1$ the empty determinant is one, and $S=z_1^2$.

\paragraph{Relation to the ordinary argument.}
The pure factors and the open orbit argument are due to \cite[Lemma 10.1 and Corollary 10.2]{FW} in their good ordinary setting. Our target includes good supersingular reduction. Sections~\ref{sec:marked}--\ref{sec:labels} specify the grid. Section~\ref{sec:hyper} gives the replacement for \cite[(9.4)]{FW}. Sections~\ref{sec:obstruction}--\ref{sec:stop} prove the transfer estimates, including the compression argument for a varying full tensor. Section~\ref{sec:finite} interpolates the powered array at the receiving prime. All asymptotics are for fixed curve, prime, rank and candidate relation. Size and cost logarithms are binary.

\paragraph{Relation to the strict regulator.}
Section~\ref{sec:direct} proves $S\ne0$ directly. The determinant equation admits a polynomial parametrization with one fewer variable than the general interpolation problem. This removes the need for a variable differential tensor and saves one auxiliary elliptic factor. Both arguments use the same estimates for the division grid and the same qualitative tensor obstruction.

\section{The marked extension}\label{sec:marked}
On the minimal equation put
\[
 X=x_E+\delta,\quad \delta=(a_1^2+4a_2)/12,\quad
 y=y_E+(a_1x_E+a_3)/2,\quad y^2=X^3+AX+B_E.
\]
We have \(\omega=dX/(2y)\), \(\eta=-X\omega\) and \(s=-X/y\). This is a good integral short equation at \(p\). For \(p=3\), complete the square first, obtaining a monic cubic \(f\) with quadratic coefficient \(b_2/4=(a_1^2+4a_2)/4\). Since \(3\mid a_3(E)\), the character sum over \(\F_3\) is zero modulo three. Modulo three it equals \(\sum_x f(x)=-b_2/4\), so \(\delta\) is integral also here. The changes preserve discriminant. For \(P\ne O\) let \(D(P)>0\) be the square root of the denominator of \(x_E(P)\) in lowest terms. All point denominators refer to the minimal equation.

Use the additive variable \(z=\int\omega\) locally, with \(X=\wp(z)\), \(2y=\wp'(z)\), \(\zeta'=-X\) and \(\sigma'/\sigma=\zeta\), where \(\sigma=z+O(z^5)\). Complex functions are interpreted in their period uniformization. At \(p\) use only convergent local or formal series. Write \(s(z)\) for the parameter evaluated at \(z\).
The universal vector extension \(E^\natural\) has coordinates \(U=(z,t)\) modulo the period pairs \((\lambda,\eta_\lambda)\), with \(\eta_\lambda=\zeta(z+\lambda)-\zeta(z)\). Use \(b=t-\zeta(z)\) off \(O\) and \(b+1/s\) near \(O\). The transition is rational and the addition law on the dense chart is
\[
 b(U+V)=b(U)+b(V)-m(P,R),\qquad m(P,R)=\frac{y(P)-y(R)}{X(P)-X(R)}
\]
for projections \(P,R\), with the tangent convention. These formulas give the algebraic extension directly. The rational transition glues the two additive charts. The rational addition given by the zeta identity extends in these charts because it is holomorphic in the complex uniformization and the source is smooth. Equivalently, use the regular local rings at the source and the absence of divisorial poles. The invariant derivatives are
\begin{equation}\label{der}
 \partial_z=2y\partial_X+(3X^2+A)\partial_y+X\partial_b,\qquad
 \partial_t=\partial_b .
\end{equation}

\subsection{The moving divisor}
Write \(m_E\) for addition and use the symmetric rigidified biextension
\[
 \cB=m_E^*\mathcal O(-O)\otimes\operatorname{pr}_1^*\mathcal O(O)
                  \otimes\operatorname{pr}_2^*\mathcal O(O)
\]
with its constant factor at the origin understood. By the theorem of the cube it has compatible multiplication in each argument. The fiber class over a fixed second argument \(Q\) is \([O]-[-Q]\), corresponding to \(Q\). Pair a nonzero vector with the rational section of the dual having divisor \(m_E^*O-\operatorname{pr}_1^*O-\operatorname{pr}_2^*O\), multiplied by \(s(Q)\) locally in the second variable. Denote the resulting scalar by \(Y\), normalized by the rigidification. The analytic section on the pullback to \(E^\natural\) is
\begin{equation}\label{H}
 \cH(U;q)=s(q)\frac{\sigma(z+q)}{\sigma(z)\sigma(q)}e^{-tq},
 \qquad Y=e^\gamma\cH(U;q).
\end{equation}
Here \(q\) is a log of \(Q\). Quasi-periods cancel for the simultaneous changes of \(z,t\). The scalar multiplication factor in this chart equals
\[
 \frac{\cH(U+V;q)}{\cH(U;q)\cH(V;q)}
 =-\frac{1}{s(Q)\bigl(m(P,R)+m(P+R,Q)\bigr)}.
\]
Indeed fix the second curve input $R$ and write $z,v,q$ for the three logarithms. The sum of slopes is
\[
 S(z)=\zeta(z+v+q)-\zeta(z)-\zeta(v)-\zeta(q)
\]
by the addition theorem \cite[\S23.10]{DLMF}. For generic $R,Q$ it has simple poles at $0,-v-q$ and zeros at $-v,-q$. The sigma quotient on the left has the inverse divisor. Its leading term at $z=0$ is $z/s(Q)$, whereas $S(z)$ has leading term $-1/z$. This proves the identity and fixes the minus sign. The divisor is exactly the quotient of the three rational dual frames. The resulting regular isomorphism agrees with rigidified multiplication because their ratio is an invertible function on $E^2$, constant and one along the identity. This argument first proves an identity of rational charts. Specialization at a pole requires a regular frame.

\paragraph{Two different collisions.}
On the joint formal neighborhood use $\widetilde Y=s(P)Y/s(P+Q)$. The divisor of the paired frame cancels there. With $s(z)=zs_1(z)$, $\sigma(z)=z\sigma_1(z)$, one obtains
\begin{equation}\label{regular}
 \widetilde{\cH}(z,t;q)=\frac{s_1(z)s_1(q)}{s_1(z+q)}
 \frac{\sigma_1(z+q)}{\sigma_1(z)\sigma_1(q)}e^{-tq}.
\end{equation}
This is one at $z=t=0$ and at $q=0$, and is regular also on $z=-q$. For affine inputs and $P+R\to-Q$ with $Q$ fixed, the output multiplier in this regular frame tends to one since $S$ has residue one and $s(-Q)=-s(Q)$. At $P+R=O$ the output of \emph{opposite lifts} is one in the rigidification. The product of their two affine input coordinates is
\begin{equation}\label{opposite}
 s(Q)^2(X(Q)-X(P)),
\end{equation}
by the sigma difference formula. Thus at $P+R=O$ the multiplier into the rigidification is the inverse of (\ref{opposite}). This distinction matters also in order two.

\subsection{Integral formal coordinates and their radii}\label{radius}
Write $u=s^2X$. The formal equation and invariant differential are
\[
 u^3-u^2+As^4u+B_Es^6=0,\quad u(0)=1,\qquad
 w(s)=\frac{dz}{ds}=1-\frac{s u'}{2u}.
\]
The partial derivative in $u$ at the origin is one. Thus $u,w$ are integral even series equal to $1+O(s^4)$. Write $z(s)=\int_0^s w$, $Z(s)=\zeta(z(s))-1/s$ and $L(s)=\log(\sigma(z(s))/s)$. Then
\[
 Z(s)=\int_0^s\frac{1-u(v)w(v)}{v^2}\,dv,\qquad
 L(s)=\int_0^s\left(\frac{w(v)-1}{v}+w(v)Z(v)\right)\,dv .
\]
The initial constants are zero. We normalize $v_p(p)=1$ in every extension.

\begin{lemma}[Uniform factorial bound]\label{factor}
For $z,Z,L,\exp(\pm L)$ and the inverse parameter $s(z)$, the coefficient in degree $h$ multiplied by $h!$ is $p$-integral. The indicated positive-degree series with zero constant are small on the closed disc of valuation at least one. Every estimate holds over all completed algebraic extensions of $\Q_p$.
\end{lemma}
\begin{proof}
Each summand from the nested integrals in degree $h$ of $L$ has denominator $h j$ for some $1\le j<h$. These are two distinct factors in $h!$ even if they have a common prime factor. Single integrals use only $h$. For an exponential of a series with zero constant, a term with $m_j$ parts of size $j$ has extra denominator dividing $\prod_j (j!)^{m_j}m_j!$, which divides $h!$ by the set partition count. For the inverse parameter iterate the integral derivation $w^{-1}d/ds$ on $s$ and evaluate at zero. The valuation of a term on the indicated disc is at least $h-v_p(h!)\ge h-(h-1)/(p-1)$ for $h>0$. This tends to infinity even at three. The same proof works in Gauss norm.
\end{proof}

Let $\mathcal F$ denote the formal group law in the coordinate $s$. In coordinates $(r,t)=(s(P),t)$ the regular vector coordinate is $b+1/r=t-Z(r)$. At $s=s(Q)$ the regular section in (\ref{regular}) is
\begin{equation}\label{regularL}
 \exp\{L(\mathcal F(r,s))-L(r)-L(s)-t z(s)\}.
\end{equation}
In particular its specialization at $r=-s$ involves no division by $\mathcal F(r,s)$. All the group identities for formal inputs hold coefficientwise over $\Q$, by the complex addition laws at the identity in the regular charts. Lemma~\ref{factor} justifies evaluating them on closed discs of valuation at least one, since $\mathcal F$ is integral there. This constructs the local exponential section without a choice of Frobenius splitting.

\subsection{The algebraic marking and its sign}\label{mark}
Take \(R_i=[M]P_i\) for one sufficiently divisible positive integer \(M\). Require \(R_i\) and the sums \(R_i+R_j\), including doubles, to be deep in the formal group at \(p\) and on the identity components at bad primes. They are nonzero by independence. Set
\[
 q_i=\log_E R_i,\quad t_i=\zeta(q_i)-1/s(q_i),\quad \ell_i=(q_i,t_i)^\tr .
\]
Over \(E^r\) take the product of the \(h_r=r(r+1)/2\) multiplicative extensions given in slot \(i\) by \(\cB(-,R_j)^\times\), \(i\le j\). Denote this semiabelian group by \(G\) and its pullback to \((E^\natural)^r\) by \(\widetilde G\). Mark the point \(\mathcal R\) over the \(R_i\) with coordinates
\[
 b_i=-1/s(R_i),\qquad
 Y_{ij}=s(R_j)\frac{D(R_i+R_j)}{D(R_i)D(R_j)}.
\]
These are algebraic. In particular each \(t_i\) is small by cancellation of principal parts. On deep points \(v_p(D(R))=v_p(\log_E R)=v_p(\sigma(\log_E R))\) by the minimal formal parameter. Hence the ratios below are units and
\begin{align}
 g_{ij}&=\log_p\frac{Y_{ij}}{\cH((q_i,t_i);q_j)}\notag\\
 &=t_iq_j+\log_p\frac{D(R_i+R_j)\sigma(q_i)\sigma(q_j)}
                         {D(R_i)D(R_j)\sigma(q_i+q_j)}
 =t_iq_j+H^0_{ij}.\label{height}
\end{align}
Here \(H^0\) polarizes \(2\log_p(D/\sigma)\), filled in symmetrically. The Bernardi differential equation uses \(-x_E=-X+\delta\). Its normalized odd sigma is therefore \(\sigma(z)\exp(\delta z^2/2)\). In particular the quadratic height on a deep point changes by $-\delta q_i^2$ on passing from the short sigma to the minimal one. Polarization gives the same sign on the cross term, with no factor two. The minimal denominator formula of \cite[\S4]{SW} yields
\begin{equation}\label{adjust}
 H^0=M^2H+\delta qq^\tr,\qquad q=(q_1,\ldots,q_r)^\tr.
\end{equation}
Use the regular coordinate to interpret the mark first. Its toric ratio $Y_{ij}/\cH$ equals $\widetilde Y_{ij}/\widetilde{\cH}$, a unit even if $q_i+q_j$ is much smaller than either summand. Equip this unit with the usual decomposition into a root of unity and a principal unit in $\Q_p$. In particular $g_{ij}\in p\Z_p$. Choose $M$ first so each $s(R_i),q_i,t_i$ has valuation at least two. The property for $t_i$ follows from $Z(s)=O(s^3)$ and Lemma~\ref{factor}. Take a fixed $n_0$ divisible by $p(p-1)$, so the root-of-unity parts die and all $n_0g_{ij}$ have valuation at least two. In these coordinates multiplication carries the mark $\mathcal R$ to $\mathcal P_0=[n_0]\mathcal R$ with additive parameters $n_0\ell_i$ and toric ratios $\exp(n_0 g_{ij})$. This follows from the formal product identity for (\ref{regularL}), also when an intermediate sum meets a chart boundary. The extension classes throughout are the original $R_j$.

\paragraph{Pure auxiliary factors.}
Take $\epsilon=2$ without CM and $\epsilon=1$ with CM. Write $s_E=r+\epsilon$ and $d_{\rm pt}=1+2r+h_r$. Append $E^\epsilon$ to $G$, $(E^\natural)^\epsilon$ to $\widetilde G$, and zero components to the mark. Use the same group symbols. These additional factors, individually denoted by $\circ$, have no toric extension. We use identical cycles in all elliptic copies.

\section{Two labelings of the division grid}\label{sec:labels}
Take \(F=\Q(i)\) in the non-CM case, and \(F=K_{\rm cm}(i)\) in the CM case with endomorphism order \(\mathcal O\) in \(K_{\rm cm}\). The derivative embeds the endomorphism ring into \(\overline\Q\) equivariantly, so all endomorphisms are defined over \(F\). Fix a complex embedding and a place \(v_0\mid p\). For \(p\nmid N\) use the representatives
\begin{equation}\label{grid}
 x=a/N,\quad 0\le a<N,\qquad [N]Y'=[a]\mathcal P_0\quad\text{in }\widetilde G .
\end{equation}
The equivalence is $(a,Y')\sim(a+N,Y'+\mathcal P_0)$. Thus reduction of a sum with one carry subtracts $\mathcal P_0$. The additive kernel contributes a unique lift with prescribed multiple. Projecting to \(G\) gives the torsion of the 1-motive \(\cM=[\Z\to G]\) pointed by \(\mathcal P_0\). Its integral label lattice \(V=\Z^d,\ d=d_{\rm pt}+2\epsilon\) has one marked, \(2s_E\) elliptic and \(h_r\) toric coordinates. Choosing a lift over \(a=1\) and a torsion basis identifies the grid with \(V/NV\). Another choice adds a linear function of \(a\) and changes the torsion basis. The total change is invertible linear modulo \(N\).
Use product labels with zero pure lifts of the marked generator. The pure grids are copies of $E^\natural[N]$. Galois acts on them by the same two-dimensional representation as on primary elliptic torsion, with no translation in the pure slots.

At infinity use the period matrix \(C_{\rm an}\) in coordinates \(x,(z_i,t_i),(\gamma_{ij})\). Its first column consists of 1 and a logarithm of \(\mathcal P_0\), the other columns use the same elliptic periods on all copies and the toric periods \(\tau=2\pi i\). For the algebraic tangent frame use \(dx,dz_i,dt_i\) and
\[
 \alpha_{ij}=d\gamma_{ij}+\zeta(q_j)\,dz_i-q_j\,dt_i
             =d\log Y_{ij}-m(P,R_j)\,dz_i
\]
with \(P\) the variable point in slot \(i\) and complex logs here. Also \(dt_i=db_i-X_i\,dz_i\). Let \(C_0\) be the matrix of the same columns in this frame.
Let $e_0$ be the marked coordinate and choose the fixed integral direction
\[
 e=e_0-\sum_{\nu=1}^\epsilon v_\nu^{(\nu)}.
\]
Superscripts indicate the auxiliary slot. Without CM use $v_1=(1,0)^\tr$ and $v_2=(0,1)^\tr$. With CM use $v_1=(1,j)^\tr$ for a fixed integer selected in Section~\ref{sec:hyper}. The auxiliary factors have zero mark, even when the tangent direction has a nonzero elliptic coordinate.
The first row of \(C_0\) is \(e_0^\tr\), and \(e_0^\tr e=1\). For a function in grid coordinates \(\theta\in[0,1)^d\), a tangent displacement \(\xi\) changes the argument by \(C_0^{-1}\xi\).
\paragraph{A uniform bound without denominators from small chords.}
If a nonzero projection $P$ has exact order $d'\mid N$, let $T$ be its torsion lift to $E^\natural$. It is unique since multiplication by $d'$ on the vector kernel is invertible. Add $T$ up to $[d'-1]T=-T$ and use $b(-T)=-b(T)$. Thus
\begin{equation}\label{chord}
 b(T)=\frac{1}{d'}\sum_{j=1}^{d'-2}m([j]P,P),\qquad
 m([j]P,P)^2=X([j]P)+X(P)+X([j+1]P).
\end{equation}
This includes the tangent, omits the vertical chord and gives the empty sum in order two. At a finite place, the parameter of a nonidentity $N$-torsion point reducing to the origin on an integral long model satisfies $|s_{\min}|_v\ge |N|_v$. Otherwise the linear term in its integral multiplication series dominates all higher terms strictly. The Laurent expansions have pole orders two and three. Points outside this ball of reduction to the origin have integral affine coordinates on the long model. Changing to the short model therefore gives bounds
\[
 |X(P)|_v\le C_v|N|_v^{-2},\quad
 |y(P)|_v\le C_v|N|_v^{-3},\quad
 |b(T)|_v\le C_v|N|_v^{-2},
\]
the last by (\ref{chord}). Constants are one outside a fixed set. This works also at bad places. A fixed integer times $N^3$ clears all three coordinates at once. At infinity the distance of a nonzero torsion point to the lattice is $\gg N^{-1}$, giving respective bounds $O(N^2),O(N^3),O(N)$ by the same identities. At the receiving place use the good short equation directly. Prime-to-$p$ torsion reduces injectively and $X,y,b$ of every nonzero torsion lift are integral, also for $p=3$.

\subsection{A regular equation in the second argument}
For the rest of this section take $s=s(Q)$ and $q=z(s)$. Work on the affine chart of an arbitrary first input $U=(P,b)$, with coordinates $X,y,b$. Define
\[
 a_P(s)=u(s)-s^2X,\qquad
 \alpha_P(s)=\frac{u(s)+s^3y}{a_P(s)},\qquad
 m(P,Q)=-\frac{\alpha_P(s)}s .
\]
The section $H_U(s)=\cH(U;z(s))$ in (\ref{H}) has $H_U(0)=1$. Logarithmic differentiation in the second argument gives
\begin{equation}\label{HT}
 \frac{H_U'}{H_U}
 =\frac1s+w(s)\{m(P,Q)-b\}
 =\frac{u'}{2u}-w(s)\left(b+\frac{sX+s^2y}{a_P(s)}\right).
\end{equation}
Indeed $\zeta(z+q)-\zeta(q)-t=m(P,Q)-b$ and $(1-w)/s=u'/(2u)$. The last expression is regular at zero. It gives an algebraic definition of the series, with no chosen elliptic log of a torsion point. In the same chart
\begin{equation}\label{invgen}
 (X-X(Q))^{-1}=-s^2/a_P(s).
\end{equation}

\begin{lemma}[One derivation for the section and the pole]\label{flow}
The power series $H_U^{\pm1}$ and (\ref{invgen}) in the variable $s$ have coefficients polynomial in $X,y,b$. Their degree-$h$ coefficients have polynomial degree $O(h+1)$, log coefficient sums $O((h+1)\log(h+2))$ at infinity, and a common denominator dividing $C^h h!$ for a fixed integer $C$ prime to $p$. They converge in Gauss norm on $v_p(s)\ge1$, $|X|_p,|y|_p,|b|_p\le1$, with norm at most one. The assertion holds simultaneously for finitely many slots with the factorial of the total degree.
\end{lemma}
\begin{proof}
Adjoin symbols for $s,u,u^{-1},(3u^2-2u+As^4)^{-1},a_P^{-1},H_U,H_U^{-1}$. Holding the first input fixed, use the derivation
\[
 \partial s=1,\qquad
 \partial u=-\frac{4As^3u+6B_Es^5}{3u^2-2u+As^4},\qquad
 \partial H_U=H_U\cdot\text{(rightmost side of (\ref{HT}))}.
\]
Use $\partial(f^{-1})=-f^{-2}\partial f$ for the inverse symbols. This is a polynomial system in the enlarged list with coefficients integral at $p$, including $p=3$. At $s=0$ all the auxiliary symbols other than $s$ are one. The formal solution follows by applying $\partial^h/h!$ and then setting the initial values. This is valid because the initial condition and the differential equations determine all coefficients in characteristic zero. The symbol for each inverse retains the product relation by differentiation.

A derivative of a monomial of degree $D$ raises its degree by a fixed constant at most, and multiplies its coefficient sum by at most $C'(D+1)$. Clear the finitely many coefficients of the vector field by $C$. Iterating proves the bounds and yields $p$-integral coefficients after multiplication by $h!$. Products at combined degree $h$ use $\prod h_i!\mid h!$. Finally apply the convergence estimate from Lemma~\ref{factor}. In particular the reciprocal of $H_U$ has norm one, and the inverse generator starts with $-s^2$.
\end{proof}

The vector translation by $(z',t')$ on this chart is given by $\exp(z'\partial_z+t'\partial_t)$ using (\ref{der}). The two derivations commute. They are polynomial with integral coefficients at $p$, so the same factorial estimate applies. Equivalently, the truncated universal Taylor identities in the complex chart agree over $\Q$ with the algebraic translation in formal parameters, hence over the receiving field. The translated chart remains integral on $v_p(z'),v_p(t')\ge1$. This gives a common closed domain for translating all nonzero torsion lifts.

For clarity, expansion of the complex formula first in $q$ gives the independent expression
\[
 \cH(U;q)=\frac{s(q)}{\sigma(q)}
 \exp\left(-bq-\sum_{h\ge2}(\partial_z^{h-2}X)(P)\frac{q^h}{h!}\right).
\]
Both expressions have the same initial value and (\ref{HT}) after the change $q=z(s)$. Only their algebraic series coefficients are transferred between places.

\begin{lemma}\label{locallabel}
At every place over \(v_0\), after a linear choice of labels \(T_i\in E^\natural[N]\) and \(\rho_{ij}\in\mu_N\), the grid on the blocks \(T_i\ne0\) for all \(i\) has coordinates
\[
 U_i=T_i+\exp_{E^\natural}(n_0x\ell_i),\qquad
 Y_{ij}=\rho_{ij}\exp(n_0xg_{ij})\,\cH(U_i;q_j).
\]
The displayed formulas use the primary indices. On each auxiliary slot \(U_\circ=T_\circ\), and the nonzero requirement includes \(T_\circ\).
The omitted fraction is at most \(s_E/N^2\).
\end{lemma}
\begin{proof}
We first construct compatible torsion lifts, then add the formal mark.

\paragraph{The prime-to-$p$ splitting.}
Fix $s=s(R_j)$. Evaluate (\ref{HT}) at a nonzero torsion lift $T$ using (\ref{chord}). We check the group law and the root chosen by this evaluation directly. For two such lifts over $P,R$ with $V=P+R\ne O$, put
\[
 d_{P,R}(s)=u+s^3y(V)-s\,m(P,R)a_V .
\]
By the multiplication formula in Section~\ref{sec:marked}, the affine product factor is $a_V/d_{P,R}$. Indeed $m(V,Q)=-(u+s^3 y(V))/(s a_V)$. All these denominators are integral units on the indicated disc. For a tangent use the same identity and the square of its slope from (\ref{chord}). If $R=-P$ use (\ref{opposite}), equal to $a_P$, so that the affine product goes to the rigidified identity after division by $a_P$.

Let $d'>1$ be the exact order of $P$. Starting with an unknown affine value $h$ at $T$, repeated addition to $[d'-1]T=-T$ and then one last addition gives
\begin{equation}\label{hensel}
 h^{d'}=a_P\prod_{j=1}^{d'-2}\frac{d_{[j]P,P}}{a_{[j+1]P}},
 \qquad h(0)=1 .
\end{equation}
For $d'=2$ this reads $h^2=a_P$. The right side is in $1+s\mathcal O[[s]]$ over the local torsion field. Recursion divides by the unit $d'$ and gives a unique integral root with that constant term. The value from (\ref{HT}) is precisely this root. To see this, work first with the fixed algebraic $T$ in a complex embedding. In (\ref{H}) the simultaneous period pairs act trivially, and the ratio of sections is the rational product factor already computed. Thus the section satisfies (\ref{hensel}) and the pairwise product identities. Each coefficient of these identities is algebraic by (\ref{HT}), so the identities hold in the local field as formal series. In particular the root agrees by uniqueness. Pairwise compatibility is needed in addition to the individual root equations. For example at an opposite pair the two logarithmic derivatives from (\ref{HT}) add to $a_P'/a_P$, and the initial product is one. The rigidification gives the value at zero. The pointwise values are in the completed torsion field and define a group section there on all prime-to-$p$ torsion. Section~\ref{sec:finite} uses polynomial truncations rather than requiring these values themselves in the global division field.

\paragraph{Independent algebraic check of the product.}
One can verify compatibility directly from the cubic and (\ref{HT}). Work at first in a function field and denote differentiation in the moving second argument by a dot, so $\dot X(Q)=2y(Q)$ and $\dot s=1/w(s)$. Write $x=X(Q)$, $y_Q=y(Q)$, $x_P=X(P)$ and similarly for $R,V=P+R$. Let $c=m(P,R)$, $n=m(V,Q)$, $m_P=m(P,Q)$ and $m_R=m(R,Q)$. The line through $P,R,-V$ is $y=cX+d$, so
\[
 (y_Q-cx-d)(y_Q+cx+d)=(x-x_P)(x-x_R)(x-x_V).
\]
Since $y_Q-cx-d=(x-x_P)(m_P-c)$ and $y_Q+cx+d=(x-x_V)(n+c)$, this gives
\[
 (n+c)(m_P-c)=x-x_R,\qquad (n+c)(m_R-c)=x-x_P .
\]
The tangent case uses a repeated root. These cancellations are in the field of the moving argument and involve no division by $x_P-x_R$. Using $x_P+x_R+x_V=c^2$ and differentiating the chord gives
\begin{equation}\label{secants}
 (n+c)(m_P+m_R-n-c)=2x+x_V-n^2=\dot n .
\end{equation}
For the last equality differentiate $n=(y_Q-y(V))/(x-x_V)$ and use $\dot y_Q=3x^2+A$ and the two cubic equations. Consequently the affine product factor $K_0=-1/(s(c+n))$ satisfies
\[
 \frac{\dot K_0}{K_0}=-\frac{\dot s}{s}-(m_P+m_R-n-c).
\]
Adding this to the logarithmic derivatives of the two input sections gives $\dot s/s+n-b_V$, because $b_V=b_P+b_R-c$ for the sum of the vector lifts. This is exactly the output equation. All three sections and $K_0$ start at one. This recovers the pairwise torsion products directly by uniqueness in characteristic zero. For opposite lifts the derivative of the product is that of $a_P$ as above. Applying the calculation to all powers of $T$ gives (\ref{hensel}) without using complex torsion periods.

\paragraph{Translation and a removable divisor.}
Take a nonzero torsion projection $P$, a formal point $D$ of parameter $r$, and $V=P+D$. Set
\[
 \alpha=\frac{u(r)+r^3y(P)}{u(r)-r^2X(P)},\qquad
 \beta=\frac{u(s)+s^3y(V)}{u(s)-s^2X(V)} .
\]
The two slopes are $-\alpha/r$ and $-\beta/s$. Write $b_D^{\rm reg}=b_D+1/r$. The new vector coordinate is $b(T)+b_D^{\rm reg}+(\alpha-1)/r$. The affine coordinates of $V$ are integral series over the local valuation ring, since the good model translates the formal neighborhood to that of the nonzero reduction of $P$. In particular $\alpha-1$ is divisible by $r^2$.

For the formal input convert back by $Y_D=\mathcal F(r,s)\widetilde Y_D/r$. The multiplication factor from the affine $P$ and regular $D$ charts into the affine $V$ chart is therefore
\begin{equation}\label{Kmix}
 K(r,s)=\frac{\mathcal F(r,s)/(r+s)}{(s\alpha+r\beta)/(r+s)}.
\end{equation}
This is a quotient of integral units with constant one. Indeed the formal inverse in the short model is $-r$. At $s=-r$ the three points $V,-D,-P$ are collinear, which gives $\beta(r,-r)=\alpha(r)$. Evaluation at $s=-r$ has kernel $(r+s)$ in the two-variable power series ring by the integral change of variables $(r,s)\mapsto(r,r+s)$. The two linear terms before division are both $r+s$. This proves the assertion uniformly, with no loss for near cancellation. At exact cancellation one may equivalently use
\[
 K(r,-r)=\frac{w(r)}{\alpha(r)+r\,\partial_s\beta(r,-r)} .
\]
Here $r$ stays fixed during differentiation, and $\partial_s\mathcal F(r,-r)=w(-r)=w(r)$ by invariance. The collision value need not be one.

The coefficient identity
\[
 H_{T+D}(s)=H_T(s)\,\widetilde{\cH}(D;z(s))\,K(r,s)
\]
uses $D$ on the left with its vector lift. It follows over the complex numbers by the product formula, hence over the torsion field by (\ref{regularL}), (\ref{HT}) and (\ref{Kmix}). These identities are in independent formal variables before evaluation. The closed domains proved above include $D=-Q$. We have now checked all chart transitions used by the construction.

For an algebraic verification, fix the formal input $D$ and its lift and take $R=D$ in (\ref{secants}), initially over the Laurent series field in $r$. The derivative of the regular input has the extra term $-\dot{\mathcal F}/\mathcal F$ relative to the affine formula, by (\ref{regularL}) and the formal zeta addition law. The product factor $K=K_0\mathcal F/r$ has the opposite extra term. The affine output therefore satisfies (\ref{HT}) with first point $V$. At $s=0$ both input sections and $K$ are one. Uniqueness proves the identity over the Laurent series field. All expressions have already been shown regular in the joint variables, and the inclusion of their power series ring into the iterated series field is injective. Thus the identity holds before any specialization, in particular at $r=-s$. This avoids evaluating either of the separate logarithmic derivatives on its polar divisor.

\paragraph{The marked label.}
In the regular chart of the formal summand take the additive parameters $n_0x\ell_i$ and the toric ratios $\exp(n_0xg_{ij})$. Since $p\nmid N$, $x=a/N$ is integral at each receiving place. For $x=1/N$ the $N$-fold sum is the mark by Section~\ref{mark}. Multiply by the torsion section for each first projection and by the independent $\rho_{ij}$. The mixed product identity gives exactly the affine formula of the lemma. Conversely subtraction of this marked summand leaves a torsion point, uniquely obtained from these labels since the remaining kernel is $\mu_N^{h_r}$ after lifting elliptic torsion. Addition of numerators with carry subtracts the mark when the representative is reduced. Hence the parametrization is linear modulo $N$, including on the omitted labels where the rigidification can be used. Each zero projection has fraction $N^{-2}$.

\end{proof}

\section{A polynomial correction in a fixed frame}\label{sec:hyper}
Suppose there is a polynomial relation at the tuple of the proposed theorem~\ref{main}. Multiply its coefficient conjugates over a finite normal extension of $\Q$ to obtain a nonzero relation $F$ over $\Q$. This operation only conjugates coefficients. Write $a=(q,t,g)$ for the $d_{\rm pt}-1$ free parameters, $a_p$ for the true tuple and $b=\deg F>0$. The symbols $F,b,L,D(a)$ in this section are local to the calculation. At a sample set $\ell_i=(q_i,t_i)^\tr$, $\chi_j=t_j+1/s(R_j)$.

\paragraph{Constant period comparison.}
At every embedding the equation and differential are rational. Use the same oriented cycles on each copy, also across embeddings, relabeling the finite grid as necessary. Let \(\Omega\) be the matrix with rows of periods of \(\omega,\eta\), arranged by the Legendre relation to have determinant \(\tau=2\pi i\). Write the first row \((\lambda,\lambda\vartheta)\). In the CM case the rational span of the period lattice is a line over \(K_{\rm cm}\), since a nonreal endomorphism acts by a scalar on the uniformization. Thus \(\vartheta\in K_{\rm cm}\setminus\Q\). This needs no freeness over the CM order. At a sample define the increment matrix by
\begin{equation}\label{increment}
\begin{aligned}
 w_i&=\xi_i-n_0\ell_i\xi_0,\quad \xi_i=(\xi_{zi},\xi_{ti})^\tr,\\
 v_{ij}&=\xi_{ij}-\chi_j\xi_{zi}+q_j\xi_{ti}-n_0g_{ij}\xi_0,\\
 M_{\rm s}^{-1}\xi&=(\xi_0,(\Omega^{-1}w_i)_i,(v_{ij}/\tau)_{i\le j}).
\end{aligned}
\end{equation}
In the last line append $\Omega^{-1}\xi_\circ$ for every pure slot. Write $M_a=M_{\rm s}$ for this comparison. Section~\ref{sec:finite} verifies the increments. In frequency coordinates $(X,(P_i'),(U_\nu),(Z_{ij}))$, the vector $V_a=\tau M_a^{-1}e$ has
\[
 X=\tau,\qquad P_i'=-n_0\tau\Omega^{-1}\ell_i,\qquad
 U_\nu=-\tau\Omega^{-1}v_\nu,\qquad Z_{ij}=-n_0g_{ij}.
\]
Only formal parameter values are used in this complex identity. The pure columns are identical at $\tau C_0^{-1}e$ because both comparisons are direct sums on those slots.
\paragraph{Which auxiliary directions work.}
Without CM take the two columns $v_1=(1,0)^\tr$, $v_2=(0,1)^\tr$, set $\mathcal U=[U_1\ U_2]$ and $L=I$. In CM take a generator $\alpha$ of the endomorphism order as a $\Z$-algebra, with nonreal differential scalar also denoted by $\alpha$. Let $D_\alpha$ be its integral matrix on cycles. With rows in the order $\omega,\eta$ the de Rham comparison gives
\[
 B_\alpha=\Omega D_\alpha\Omega^{-1}
   =\begin{pmatrix}\alpha&0\\ c_\alpha&\bar\alpha\end{pmatrix}.
\]
Indeed each column is a cycle and pullback acts on the rows of its integrals. The first row uses the invariant differential, and the second diagonal entry follows from the characteristic polynomial on cycles. The entries are in the CM field because all endomorphisms are defined there and the differential classes are rational. For $v_1=(1,j)^\tr$ use
\[
 j=\begin{cases}0&c_\alpha\ne0,\\1&c_\alpha=0.\end{cases}
 \qquad
 \det[v_1\ B_\alpha v_1]=c_\alpha+(\bar\alpha-\alpha)j\ne0.
\]
In particular a fixed guess $j=1$ is unnecessary. This choice puts $U_1$ off both eigenlines of $D_\alpha$. Set
\[
 \mathcal U=[U_1\ D_\alpha U_1],\qquad L=[v_1\ B_\alpha v_1].
\]
In either case $\mathcal U=-\tau\Omega^{-1}L$ at the comparison, so $\Delta=\det\mathcal U=\tau\det L\ne0$. The same assertion holds for the auxiliary part of the distinguished vector.

\paragraph{A CM example.}
The fixed choice $j=1$ can actually fail. For this calculation use the displayed short frame on $y^2=X^3-35X-98$. Put $\alpha=(1+\sqrt{-7})/2$, $b=\alpha-4$, $u=X-b$, $T=3b^2-35$. Here $b$ is a root of the cubic. Substitution shows that
\[
 \phi(X,y)=\left((X+T/u)/\alpha^2,\ y(1-T/u^2)/\alpha^3\right)
\]
maps the curve to itself and fixes the origin at infinity. Its pullback takes $\omega$ to $\alpha\omega$. Since $d(y/u)=(u-T/u)\omega$,
\[
 \alpha\phi^*\eta=2\eta+b\omega+d(y/u).
\]
Thus $c_\alpha=b/\alpha=\sqrt{-7}$ in this frame. The determinant for $j=1$ vanishes, while $j=0$ works. This calculation illustrates the dependence on the algebraic frame.

The two failure modes can be seen directly. In CM the direction $(0,1)^\tr$ is an eigenvector of $B_\alpha$. Its Betti column $U$ lies on an eigenline, generally defined only over the CM field. For $k\ge2$ the polynomial
\[
 X^{k-2}\det[U\ D_\alpha U]
\]
is nevertheless rational and nonzero as a polynomial. Its kernel on symmetric tensors is Galois stable over the chosen base field, since a commuting matrix multiplies the determinant by its own determinant. It contains the distinguished tensor for that bad choice. In the non-CM case with just the second auxiliary column, replacing the missing first column by itself plus a scalar multiple of the second and changing $t_i$ by the opposite multiple of $q_i$ leaves the primary pairs and the available column unchanged. This frame ambiguity precludes recovery of all formal coordinates by that calculation. The choices above eliminate both defects.

\begin{lemma}[An unrestricted relation gives one hyperplane]\label{frame}
For every raw rational polynomial $F$ of degree $b>0$ there is a nonzero rational homogeneous frequency polynomial of degree $k\ge2$ vanishing at all samples on $F=0$.
\end{lemma}
\begin{proof}
In formal frequency variables set
\[
 Q_i=L(\adj\mathcal U)P_i'/n_0,\qquad
 J_{ij}=-(\det L)XZ_{ij}/n_0,\qquad
 \mathcal F=\Delta^b F((Q_i/\Delta)_i,(J_{ij}/\Delta)_{i\le j}).
\]
The last expression is a polynomial after expansion. All three ingredients $Q,J,\Delta$ have degree two. At a sample $Q_i=\Delta(q_i,t_i)^\tr$, $J_{ij}=\Delta g_{ij}$, giving exactly $\Delta^bF(a)$. Fix any invertible formal auxiliary frame and $X=1$. The $P_i'$ and $Z_{ij}$ give arbitrary arguments of $F$, so $\mathcal F$ is nonzero. In CM multiply by its coefficient conjugate, obtaining degree $4b$. Else the degree is $2b$. The same cycles can be used at all embeddings since $E,\omega,\eta$ are rational. The norm product vanishes if its chosen factor vanishes. In the orbit-sum basis of invariant symmetric tensors the resulting polynomial is a nonzero linear functional on $\Sym^k\Q^d$. Its kernel $W_*$ is fixed.
\end{proof}

\paragraph{The full coefficient norm.}
Let $\mathcal L_*$ be the homogeneous functional in Lemma~\ref{frame} with coefficient norm included in CM. Write $G(a)=\mathcal L_*(V_a^{\otimes k})$.
In the non-CM case $G(a)=\tau^b F(a)$. In CM the first factor has value $(\tau\det L)^bF(a)$. For the coefficient conjugate the auxiliary matrix uses the same integral $D_\alpha$, so its determinant is unchanged. Its argument is
\[
 ((\bar L L^{-1}\ell_i)_i,\ ((\det\bar L/\det L)g_{ij})_{i\le j}).
\]
Consequently $G(a)=(\tau\det L)^{2b}F(a)F(T_{\rm cm}a)$ with $T_{\rm cm}$ the displayed invertible transformation. In fact $T_{\rm cm}$ is rational. For $d_\alpha=\Tr(\alpha)$ we have $\bar B_\alpha=d_\alpha I-B_\alpha$. Choose nonzero trace-zero $\beta$ in the CM field. Then $w=(B_\alpha-d_\alpha I/2)v_1/\beta$ is rational and independent of $v_1$. Thus
\[
 L=[v_1\ w]\begin{pmatrix}1&d_\alpha/2\\0&\beta\end{pmatrix},
 \quad
 \bar L L^{-1}=[v_1\ w]\diag(1,-1)[v_1\ w]^{-1},
 \quad \det\bar L/\det L=-1 .
\]
The reflection is unchanged on interchanging the embeddings. Hence
\[
 G(a)=c_\infty F_0(a),\qquad
 F_0=\begin{cases} F &\text{without CM},\\
 F\,(F\circ T_{\rm cm}) &\text{with CM},
 \end{cases}
 \qquad F_0\in\Q[a]\setminus\{0\}.
\]
Only the constant depends on the periods. In particular the homogeneous polynomial functional is evaluated using the same cycles on the rational curve at every embedding. The conjugation in its definition acts on coefficients while leaving the formal variables fixed.

\paragraph{A single correction for both cases.}
Choose one rational tuple $a^*$ with $F_0(a^*)\ne0$. Define a tangent vector $e^*(a)$ with first and auxiliary components of $e$, primary components $\xi_i=n_0(\ell_i-\ell_i^*)$, and toric components
\[
 \xi_{ij}=n_0(g_{ij}-g_{ij}^*)+\chi_j\xi_{zi}-q_j\xi_{ti}.
\]
Then $\tau M_a^{-1}e^*(a)=V_{a^*}$ identically. Use the rational polynomial full contraction
\[
 D(a)=e^{\otimes k}-\frac{F_0(a)}{F_0(a^*)}e^*(a)^{\otimes k}.
\]
At the true tuple $D(a)=e^{\otimes k}$. Its transformed tensor is killed by $\mathcal L_*$ since
\[
 G(a)-F_0(a)G(a^*)/F_0(a^*)=0.
\]
This uses the full product at the auxiliary tuple. The original factor alone can be nonzero while its conjugate vanishes.

Write $s_*=\binom{d+k-1}k$. With $W_*=\ker\mathcal L_*$ inside invariant symmetric tensors, the result is
\begin{equation}\label{correct}
 D(a_p)=e^{\otimes k},\qquad h_a=(\tau M_a^{-1})^{\otimes k}D(a)\in (W_*)_\C,\qquad
 \dim W_*=s_*-1 .
\end{equation}
The entries of $D(a)$ are rational polynomials of degree at most $\deg F_0+2k$. Clearing their coefficients requires one fixed integer. A sample may have $h_a=0$, for instance at $a=a^*$. The construction below permits this case. We will denote $D(a)$ by $\mathsf D^{\rm full}_a$ to distinguish it from the scale $D$.

\section{A qualitative obstruction for division fields}\label{sec:obstruction}
We prove the version needed here of the trace and compression obstruction of \cite[\S\S4--6]{LGK} and \cite[\S3 and Appendix A]{FW}. Fix the above \(d,k\), \(b=d^k\), and let \(m\) tend to infinity through integers. Write
\begin{equation}\label{scales}
\begin{gathered}
 X_{\rm sc}=\log m,\quad U=\lceil X_{\rm sc}^{10k+10}\rceil,\quad
 R=2^{(\log X_{\rm sc})^2},\quad L=\lceil X_{\rm sc}^3\rceil,\quad N=m^k,\\
 a_*=(100bk)^{-1},\quad P=mD^{2a_*},\quad
 Q_*=\lceil mD^{a_*/2}\rceil,\quad T=U^{20}.
\end{gathered}
\end{equation}
The scale \(D\) satisfies \(\log R=o(\log D)\) and \(\log D=o(\log m)\). It is unrelated to the point denominator \(D(P_i)\). For each fixed \(c>0\),
\begin{equation}\label{orders}
 U^c=o(R),\qquad mR^c=o(Q_*),\qquad Q_*=o(D^{-a_*}P),\qquad PR^c=m^{1+o(1)} .
\end{equation}
Call a quantity negligible if it is \(o(U^{-c})\) for every fixed \(c>0\). These asymptotics can have very large thresholds. The proof here and in Sections \ref{sec:chain}--\ref{sec:stop} uses fixed \(d\ge2,\ k\ge2\), with no lower bound on \(k/d\). In particular the later discount of eight is independent of these dimensions.

\subsection{Chains and their cost}
For \(\nu\ge1,\ d_0\ge2,\ \nu+\log d_0\le U/2\), define an array with a bit at each of \(\nu\) stations and an endpoint index \((y,j)\) at each end, where \(y\) is a bit word and \(1\le j\le d_0\). For the word \(z\) of emitted bits the target is
\[
 Y_1(z)_{(y',j'),(y,j)}=\mathbf 1_{y'=z=y}\mathbf 1_{j'=j}.
\]
A chain represents an array by the two endpoint maps and the product of \(\nu\) station matrices, each selected by its bit. A compressed chain has state dimension \(A_0 I_0 H_0\). Each station matrix is a sum of the main action
\[
 e_a\otimes e_i\otimes v\longmapsto e_a\otimes e_i\otimes L_{j,z_j}(a)v
\]
and a correction of negligible rank divided by state dimension. The main matrix is independent of the index \(i\). The required dimensions satisfy
\begin{equation}\label{tests}
 \log(A_0 I_0 H_0)\le \nu+\log d_0+U^{-\omega(1)},\qquad
 \frac{\nu-\log A_0-2\log H_0}{\log U}\longrightarrow+\infty.
\end{equation}
Use Euclidean operator norms and the Frobenius norm on all array entries together. For arithmetic applications assume log norms of endpoints, main parts and corrections at most \(m^{O(1)}\). All estimates are uniform in families at a given scale.

Write \(Y=Y_1^{\otimes T}\), \(F_*=4U^{21}\), \(K_0=F_*(F_*+2)\). In this section \(w\) denotes the nominal wire and triple value for the target placement specified below. The integer \(F_*\) is unrelated to the field \(F\). We follow the second amplification in \cite[Appendix A]{FW} with a fixed finite criterion and new scales.

\subsection{The only external tensor obstruction}\label{input}

A wire of size $d$ between two plane sites is a shared index of size $d$ with cost $\operatorname{distance}\cdot\log d$. A supply consists of a product of wires followed by a linear operation at each individual site, with co-located legs grouped. Intermediate sites are allowed. For a finite tensor $B$ with a placement write $\TP(B,p)$ when for every $\epsilon>0$ all sufficiently large $s$ admit an exact expression of $B^{\otimes s}$ as a sum of at most $2^{\epsilon s}$ supplies each of cost at most $(p+\epsilon)s$. The supply may differ between summands. Let $\cost(B)$ be the infimum of such nonnegative $p$.

Here is the precise translation to the source definitions. Index an array by the product of its individual legs. The relation at a site $s$ is equality of all legs there, with the universal relation if there are none. A finite family of site matrices $A_s$ gives a kernel
\[
 f(x,y)=c\prod_s A_s(x_s,y_s),\qquad U(y)=\sum_x T(x)f(x,y).
\]
This is the product condition \texttt{Layout.Pure} and the finite form of \texttt{Layout.Res}. Sites with only incoming legs use a functional. A site absent from an input can prepare a vector. A permutation of legs within each site is an invertible restriction. Composing restrictions sums over the intermediate indices independently at each site, and taking products juxtaposes their wire sets. In particular all auxiliary contractions below are of this form.

A target is a finite product of wires and triple copies, allowing sitewise reindexing. A triple copy shares an index at three sites, with nominal value the triangle semiperimeter times the logarithm of its size. Denote the total nominal value by $w$. The following is the obstruction field of \texttt{RobustPrice} in the pinned Lean source \cite{Rob}. It makes no assertion about a numerical rate of onset.

\medskip\noindent
\textit{Qualitative obstruction.} Fix a target $Y$ and integers $u,v\ge0$, reals $g>0,\ h\ge0$, with $uh<vg$. For all sufficiently large integers $r$ there do not exist arrays $Z_r,D_r$ on the layout of $Y^{\otimes r}$ satisfying simultaneously
\begin{align*}
 \TP(Z_r,(w-g)r),\quad&\TP(D_r,(w+h)r),\\
 Z_r\in2^{-ur}\Z,\quad&D_r\in 2^{vr}\Z\quad\text{entrywise},\\
 \norm{Y^{\otimes r}-Z_r-D_r}_1&\le 2^{-r}.
\end{align*}
The last norm is the sum over all entries of the absolute values. The source supplies this field through \texttt{RobustPrice.assembled}. We use this statement as an external theorem. We never use equality of nominal and optimal supply cost.

Here the width bound used in the finite argument means that an arbitrary shared index of positive size $n$ on any finite list of sites in the support costs at most $2\log n$. A tree of length at most two supplies this by copying the incoming label at each branch, and copying locally at repeated sites. If the list is empty its closed contraction is a scalar. This accounts for the width premise even when the tree uses extra sites.

\subsubsection{An upper bound for sums without a spectral functional}

For $M$ entries on sites connected by a tree of length $L>0$, a supply of cost $L\log M$ suffices. Share the label enumerating the entries down the tree, attach the coefficient at one site and read the corresponding local index at each output. This also handles the zero tensor. Taking the infimum in $\TP$ loses nothing by decreasing $\epsilon$. Products are subadditive, and restrictions preserve upper bounds. Also
$\cost(B^{\otimes k})=k\cost(B)$ for $k\ge1$. One direction follows from products. For the other, split a large power into blocks of $k$ and a bounded residual power, using exact supplies for the residual and rescaling the accuracy parameter.

For a fixed finite family on the same output placement,
\begin{equation}\label{sum}
 \cost\left(\sum_{j=1}^s B_j\right)
 \le L\log\sum_{j=1}^s 2^{\cost(B_j)/L}
 \le\max_j\cost(B_j)+L\log s .
\end{equation}
To see this, expand the $n$-th power by types $(n_1,\ldots,n_s)$. For each type use one ordering and take products of supplies for the powers $B_j^{\otimes n_j}$. At most $2^{\epsilon n}$ summands suffice, of cost at most $\sum n_j\cost(B_j)+\epsilon n+O_\epsilon(1)$. Use an exact supply for powers below the individual thresholds. For each summand distribute a single shared label enumerating the $\binom{n}{n_1,\ldots,n_s}$ distinct shuffles along the output tree. Each output site conditionally permutes its own legs. Contracting the shared label realizes the whole type by linearity. This operation needs no access to the internal sites of individual supplies. The multinomial theorem bounds the total cost per summand by $nL\log\sum_j 2^{\cost(B_j)/L}+\epsilon n+O_\epsilon(1)$. The number of types is polynomial for the fixed family. Decrease $\epsilon$ to conclude. This proof permits cancellation and arbitrary scalar multiples. For zero summands use the zero local map. If all the output legs are at one site, every array can be prepared there at cost zero. In the other cases take a positive tree length. For a fixed $r$, even a family of $3^r$ terms here is fixed before the power $n$ in this argument tends to infinity.

\subsection{A finite bridge to the eventual obstruction}\label{bridge}

\begin{lemma}[Eight units suffice]\label{eight}
Fix a target $Y$ of nominal value $w$ whose sites admit a tree of length at most two. Let ${F_*},m,Q$ be positive integers and $K_0={F_*}({F_*}+2)$. Suppose ${F_*}$ is at least twice the log entry count of $Y$ and $\norm{Y}_1+1\le 2^{F_*}$. Then the qualitative obstruction precludes
\begin{align*}
 Y&=Z+G+E,\quad \cost(Z)\le w-8,\quad \norm{E}_1\le 2^{-K_0},\\
 Z&\in 2^{-m}\Z,\qquad G\in 2^Q\Z\quad\text{entrywise},\qquad Q\ge mK_0 .
\end{align*}
\end{lemma}

\begin{proof}
The parameters for the external theorem will be
\begin{equation}\label{budget}
 u=m,\qquad v=m({F_*}+1),\qquad g=1,\qquad h={F_*} .
\end{equation}
In particular $vg-uh=m>0$. Freeze the entire instance, including ${F_*},m,Q$, the site positions, array sizes and all coefficients. For any $r\ge1$ first expand
\[
 Y^{\otimes r}=(E+(Y-E))^{\otimes r}.
\]
Discard the terms with $e$ occurrences of $E$ such that ${F_*}e\ge r$. There are at most $2^r$ terms, and $\norm{Y-E}_1\le2^{F_*}$. Multiplicativity of entrywise $\ell^1$ on products gives total discarded norm at most
\[
 2^{r+{F_*}r-K_0\lceil r/{F_*}\rceil}\le 2^{-r}.
\]
We have used no bound on the separate norms of $G$ and $Z$. Expanding them before this estimate would lose that protection.

Now replace $Y-E$ by $Z+G$ in each retained term. Write $a$ for the number of $G$ slots. Collect all words with ${F_*}a\ge r$ in $D_r$ and the rest in $Z_r$. These are exactly the two arrays required in \S\ref{input}.

\paragraph{Lattices.}
$E=Y-Z-G$ is itself in $2^{-m}\Z$ entrywise, since $Y$ is integral. Every word therefore has denominator dividing $2^{mr}$. A word going into $D_r$ additionally has
\[
 Qa-mr\ \ge\ m{F_*}({F_*}+2)a-mr\ \ge\ m({F_*}+1)r=vr
\]
bits of divisibility. Addition preserves both lattice inclusions. The conservative subtraction of $mr$ charges even the $G$ slots.

\paragraph{Supplies.}
$D_r$ is a single array with the format of $r$ copies. The entry-enumeration bound gives cost at most ${F_*}r$ because the log entry count multiplies by $r$. Thus $\TP(D_r,(w+h)r)$ holds. For a word going into $Z_r$ each of ${F_*}e,{F_*}a$ is strictly less than $r$. Since $w\ge8$ and $\cost(Z)\le w-8$, its cost is at most
\[
 (r-e-a)(w-8)+(e+a){F_*}\le (w-6)r .
\]
There are at most $3^r$ words, so (\ref{sum}) gives $\cost(Z_r)\le (w-6+2\log3)r\le(w-1)r$. This proves its $\TP$ bound. The discarded norm was already at most $2^{-r}$. Conditions (\ref{budget}) now contradict the obstruction for all sufficiently large $r$ with this one fixed target.
\end{proof}

\paragraph{Choice of the universal budget.}
In Lemma~\ref{eight} take ${F_*}$ at least twice the log entry count of $Y$, with the stated norm bound. This is enough simultaneously for every array in every powered format. In our application
\[
 \log\#\mathrm{entries}(Y)=T(3\nu+2\log d_0)\le \tfrac32 U^{21},
 \qquad \log\norm{Y}_1=T(\nu+\log d_0)\le \tfrac12 U^{21}.
\]
Here $\norm{Y}_1$ denotes the entrywise norm of the powered target. Thus ${F_*}=4U^{21}$ is sufficient and $Q_*/m\ge D^{a_*/2}\gg U^{42}$ with the ratio tending to infinity. The threshold $Q_*\ge mK_0$ follows. No uniform onset in $m$ is needed for either $r$ or the auxiliary power in the definition of $\TP$. The order of quantifiers is essential.

\subsection{The obstruction for the compressed chains}
\begin{lemma}\label{price}
Let $Z$ be a sum of at most $2^{O(U)}$ scalar multiples of $T$-th powers of the compressed chains above. Allow arbitrary values of the shared entries and rank factors, without norm bounds. There is no decomposition
\[
 Y=Z+G+E',\qquad Z\in2^{-m}\Z,\qquad G\in2^{Q_*}\Z
 \quad\text{entrywise},\qquad \norm{E'}_1\le 2^{-K_0}
\]
along an unbounded sequence of levels.
\end{lemma}
\begin{proof}
We first bound the cost of one chain and then apply Lemma~\ref{eight}.
\paragraph{Placement and a single live matrix.}

Use endpoints $(0,0),(1,0)$ and apex $(1/2,\eta)$ with $\eta=U^{-8}$. Station $j$ lies on the incoming segment at abscissa $1/2-(\nu-j)U^{-3}/\nu$. Set $1+2\gamma=\sqrt{1+4\eta^2}$. Write $\ell_j$ for each successive step length on the upper path, including the last step to the output, and $a_j$ for its horizontal projection. The output sites lie on a path of length $1+2\gamma<2$. The nominal target value for one copy is
\begin{equation}\label{nominal}
 w_1=(1+\gamma)\nu+\log d_0+O(\gamma U^{-2}).
\end{equation}
Indeed moving the apex back along the incoming segment by distance $s$ reduces the two-leg length by at most $s(1-\cos(2\arctan(2\eta)))$ by convexity of the outgoing distance. Here $s=O(U^{-3})$. Each bit incurs half this change. The target consists of $\nu$ triple copies of a bit and one wire of size $d_0$, with only sitewise permutations. Consequently $Y$ is a target of nominal value $w=Tw_1$.
Explicitly the coordinate identification for one copy is
\[
 (z,(y',j'),(y,j))\longmapsto
 \left(((y_i,z_i,y'_i))_{i=1}^{\nu},(j,j')\right).
\]
The inverse reads the three strings and the two labels. This bijection preserves the relation at every plane site in both directions. In this format the entry is the product of the triple equality indicators and the wire equality indicator. The exact nominal value is
\[
 w_1=\sum_{i=1}^{\nu}\frac{1+|l-s_i|+|s_i-t|}{2}+\log d_0
\]
for endpoints $l,t$ and stations $s_i$. This realizes the constructors \texttt{IsTarget.pi}, \texttt{prod} and \texttt{pow}, with the bit alphabets of size two. The approximation in (\ref{nominal}) is used only in an upper bound for the discounted cost.

First suppose the main actions have the form $I_c\otimes L_{j,z}$ on dimension $cd$, where $\log(cd)\le\nu+\log d_0+U^{-100}$, $\nu-2\log d\ge1$ and each correction has rank at most $cdU^{-500}$. For the main step send the $c$ label along the projection and the $d$ label upstairs. The bit and the live matrix are produced at the upper destination by a linear map. This is an exact supply of cost
\[
 B_j=a_j\log c+\ell_j\log d.
\]
Stack the two symbol corrections into a single matrix with the symbol on the output side. Its rank is at most $2cdU^{-500}$. If nonzero, send the intermediate rank index upstairs and use vertical wires for the incoming and outgoing $c$ labels. The cost exceeds $B_j$ by at most
\[
 \ell_j(1-500\log U)+4\eta U\le-350\ell_j\log U.
\]
Here $\ell_j-a_j\le2\eta$, $\log c\le U$ and $\ell_j\ge U^{-4}$. The four local sites have a connecting tree of length $L_j\le\ell_j+2\eta\le2\ell_j$. Apply (\ref{sum}) to this one step before any contractions. The surcharge is at most
\[
 L_j\log(1+2^{-350\ell_j\log U/L_j})
 \le (2/\ln2)\ell_j U^{-175}.
\]
For zero correction the surcharge is zero. Contracting adjacent labels at their own sites, including the final identity step and both endpoints, gives total cost at most
\[
 \log(cd)+2\gamma\log d+O(U^{-175})\le w_1-\gamma/2
\]
by (\ref{nominal}) and $\gamma\asymp U^{-16}$. This uses tree lengths alone.

\paragraph{Making the general active blocks fit.}

Use the moving-index construction of \cite[\S5]{LGK} and \cite[Appendix A]{FW}. Set
\[
 s=\max(1,\lfloor\sqrt{A_0}/U^{300}\rfloor),\quad
 b_0=\lceil A_0/s\rceil,\quad J=b_0+\nu(s-1).
\]
Assign distinct pairs $(a,b)$ in $[0,s)\times[0,b_0)$ to the active labels. At time $j$ encode each as $(a,y=b+ja)$. Extend all actions by zero between the appropriate images, using the respective time-dependent coordinate inclusions. The embedding at a common time cancels with its transpose on the old space, preserving the entire product and all correction ranks. Put $c=sI_0$, $d=JH_0$. For $s=1$ there is no padding. Otherwise
\[
 sJ/A_0\le1+s/A_0+\nu s^2/A_0\le1+O(U^{-599}).
\]
Also $J=O(U^{300}\sqrt{A_0})$ in both cases. Thus (\ref{tests}) gives the preceding dimension bounds.

Keep the padded corrections and endpoints fixed. For a main transition $y\to y'$ use the matrix of the assigned pair
$(y'-y,y-(j-1)(y'-y))$, or zero if unassigned, keeping $a$ and the inactive index fixed. Multiply by $x^{(y'-y-a)^2}$. At zero this is the padded original chain. For $x\ne0$ the identity
\[
 (y'-y-a)^2=(y'-y)^2+(-2ay'+ja^2)-(-2ay+(j-1)a^2)
\]
separates the weights into one independent of $a$ and two diagonal changes at consecutive times. Those changes cancel internally, with corresponding endpoint changes. They preserve all correction ranks. The main actions after the changes have the required $I_c$ factor. If the polynomial chain before basis changes has degree $d_x$, interpolate its $k$-th power at zero from $1+kd_x$ nonzero values. By (\ref{sum}) the cost per copy increases by at most $2\log(1+kd_x)/k\to0$ at fixed dimensions. The very same bound therefore holds at zero, even for arbitrary coefficients of the shared entries and rank factors.

More explicitly, put $D_j(a,y)=x^{-2ay+ja^2}$ diagonally. The new main transition before conjugation is $D_j(I_c\otimes \mathcal B_j)D_{j-1}^{-1}$, where $\mathcal B_j$ uses the decoded transition and weight $x^{(y'-y)^2}$. Replace a correction $R_j$ by $D_j^{-1}R_jD_{j-1}$ and absorb the two remaining diagonal factors at the endpoints. This identity is used only for $x\ne0$. At zero an exponent of zero forces $y'=y+a$. For this transition the decoded pair is exactly $(a,y-(j-1)a)$, so unassigned pairs produce zero, including in partially filled rows.

Finally, for at most $2^{CU}$ scalar multiples of $T$-th powers of these chains, (\ref{sum}) gives
\[
 \cost(Z)\le w-T\gamma/2+2CU\le w-U^4/4+2CU\le w-8
\]
eventually. The first inequality is purely an upper bound from supplies. Lemma~\ref{eight} now proves the assertion.

\end{proof}

\subsection{Fields, size and approximation}
Take \(K=K_N=F(\cM[N],E[N],\mu_N)\), with \(d_K=[K:\Q]\), \(\rd(K)=|\operatorname{disc} K|^{1/d_K}\). It is Galois over \(F\), totally imaginary, and contains all grid entries by uniqueness across the vector kernel. Both \(d_K\) and \(\rd(K)\) are \(N^{O(1)}\). The degree follows from the action on fixed-rank modules. Outside a fixed finite set \(S_0\) and the primes dividing \(N\), multiplication on the semiabelian models is finite \'etale and the marking is integral. At a place above \(w\) of \(F\) the different exponent is at most \(e-1+e\operatorname{ord}_w(e)\) by the Eisenstein derivative after removing the unramified part. As \(e\mid[K:F]\), the discriminant formula gives the upper bound
\(\rd(F)[K:F]\prod_{\ell\in S_0\text{ or }\ell\mid N}\ell\).

Use absolute values extending the ordinary ones on \(\Q\), with local weights \(\omega_v=[K_v:\Q_{v|_{\Q}}]/d_K\). For a tuple \(A\) put
\[
 L_v(A)=\log\max(1,\max_{a\in A}|a|_v),\qquad
 \mathrm{size}(A)=\max_{v\mid\infty} L_v(A)+\sum_{v\nmid\infty}\omega_v L_v(A).
\]
The weighted height uses a weighted sum at infinity as well. We always take one representative for each complex place in weighted sums and both embeddings in a trace. Joint size means that the maximum is taken on the whole family before summing. The finite part is \(\log \mathcal N(\mathfrak a)\) for the common denominator ideal, with \(\mathcal N(I)=(\mathrm N I)^{1/d_K}\).

We use the following covering fact, as in \cite[Lemma 5.2]{FW}. A coset of a fractional ideal \(I\) meets arbitrary archimedean balls with radii \(r_v\) if
\begin{equation}\label{cover}
 \prod_{v\mid\infty}r_v^{\omega_v}\ \ge\ d_K\rd(K)\mathcal N(I).
\end{equation}
Indeed use the complex Minkowski coordinates scaled by \(\sqrt2/r_v\). The dual is obtained from the conjugate inverse ideal times the inverse different with the reciprocal change of scale. The arithmetic-geometric mean bounds its minimum below by \(\sqrt{d_K}\prod r_v^{\omega_v}/(\rd(K)\mathcal N(I))\). Euclidean transference \(\mu\lambda_1^*\le d_K/2\) suffices \cite[(2.2)]{Ban}. Finite conditions first select a coset by the Chinese remainder theorem. Equivalently, when all finite ball radii are in the value groups, the product of radii over \emph{all} places need only be at least \(d_K\rd(K)\), with standard integral balls almost everywhere.

\begin{prop}[Trace obstruction]\label{trace}
Suppose an array \(\cT\) over \(K\) has size \(mR^{O(1)}\) and relative Frobenius error at most \(2^{-U^{50}}\) from \(Y_1\) at the distinguished embedding. Neither of the following cases is possible on an unbounded sequence.
\begin{enumerate}
\item At other complex places of total weight at least \(D^{-a_*}\), the image is within absolute Frobenius error \(2^{-P}\) of compressed chains.
\item At places above \(p\) of total weight at least \(D^{-a_*}\),
\[
 \left\|\cT^{\otimes T}-\sum_j c_{vj}\cT_{vj}^{\otimes T}\right\|_{v,\max}\le 2^{-P}.
\]
There are at most \(2^{O(U)}\) samples per place, \(c_{vj}\in K_v\) arbitrary, and \(\cT_{vj}\) have size \(PR^{O(1)}\) over \(K\). At every complex embedding each sample has compressed models with absolute Frobenius error at most \(2^{-PR^{C_*}}\) for every fixed \(C_*>0\).
\end{enumerate}
\end{prop}
\begin{proof}
Write \(H=1+\max_\sigma\norm{\sigma\cT}_F\) and \(\mathfrak a\) for the denominator ideal. Then \(T\log(H\mathcal N(\mathfrak a))=mR^{O(1)}=o(Q_*)\). The absolute Frobenius error after powering and then taking the real part at the distinguished place is at most \(2T\,2^{-U^{50}+U^{21}/4}\) eventually, by the relative error hypothesis and \(\log\norm{Y}_F\le U^{21}/4\). Target a multiplier \(\xi\) near \(1/2\) at that complex place and zero at the others. The two conjugate embeddings together give the real part.

In case 1 use radii \(2^{P/3}\) at the selected places and \(2^{-Q_*}\) elsewhere, with \(I=2^{Q_*}\mathfrak a^T\). The weighted log product is at least \(D^{-a_*}P/3-Q_*\), sufficient by (\ref{orders}) and (\ref{cover}). Take
\[
 G=\Tr_{K/\Q}(\xi\cT^{\otimes T}),\qquad
 Z'=-\sum_{\sigma\ {\rm selected}}\sigma(\xi)Z_\sigma^{\otimes T}
\]
with conjugate models in pairs. The additional absolute error in approximating \(Y\) by \(G+Z'\) is bounded by \(d_K(2^{-Q_*}H^T+2^{-2P/3}TH^{T-1})\).

In case 2 keep radius \(2^{-Q_*}\) everywhere at infinity. Enlarge the preceding ideal at selected places by \(p^{-\lfloor P/(3\log p)\rfloor}\). This saves at least \(D^{-a_*}(P/3-\log p)\) in log norm, so (\ref{cover}) again applies. Now \(|\xi|_v\le2^{P/3}\) there. For each sample with denominator \(\mathfrak a_{vj}\) choose \(\lambda_{vj}\) congruent to \(\xi c_{vj}\) at \(v\) and zero at all other finite places modulo \(2^{Q_*}\mathfrak a_{vj}^T\). A temporary denominator can be cleared and restored. The approximation bound for a coset gives \(\llog|\sigma\lambda_{vj}|\le PR^{O(1)}\), independent of the local target. Put
\[
 G=\Tr_{K/\Q}\left(\xi\cT^{\otimes T}-\sum_{v,j}\lambda_{vj}\cT_{vj}^{\otimes T}\right),
 \qquad Z'=\sum_{\sigma,v,j}\sigma(\lambda_{vj})Z_{\sigma vj}^{\otimes T}.
\]
Here the \(Z_{\sigma vj}\) are the compressed models in conjugate pairs. The local residual multiplied by \(\xi\) at a selected place has norm at most \(2^{-2P/3}\). By the congruences the entries before trace lie in \(2^{Q_*}\mathcal O_K\) and the traced entries lie in \(2^{Q_*}\Z\). There is no division by a local degree. More explicitly, at a selected place the pre-trace expression is the sum of $\xi$ times the local residual and terms in $2^{Q_*}\mathcal O_{K_v}$ from the congruences. Because $p$ is odd, the first term is integral there and $2^{Q_*}$ is a unit there. At every place above two all the separate terms already lie in $2^{Q_*}\mathcal O_{K_v}$, and the other unselected places give integrality. The local coefficient bound on the residual is therefore sufficient even for unbounded interpolation weights. The absolute error from replacing the samples is at most \(2^{-PR^{C_*}+PR^{O(1)}}\), by telescoping with the bounds for the complete samples and lifts. Choose \(C_*\) after those bounds. The other absolute error is at most \(d_K2^{-Q_*}H^T\). All these errors are negligible.

\paragraph{Exact reality in case 2.}
The field contains $i$, so the embeddings occur in disjoint pairs $\sigma,\bar\sigma$ with $\bar\sigma(x)=\overline{\sigma(x)}$. No normality over $\Q$ is needed. For each fixed $(v,j)$ choose a model on one representative and use the conjugate of its entire presentation on the partner, including both endpoint matrices and each rank factor. The output array uses the original output coordinates with any internal relabeling already absorbed. Conjugation preserves the compressed format, the ranks and the Frobenius error. With $A=\sigma(\lambda_{vj})Z_{\sigma vj}^{\otimes T}$ the pair contributes $A+\bar A$, entrywise real exactly. Here $v$ is held fixed. The conjugate of a local interpolation coefficient is never needed. The field trace is unnormalized, so there is no extra factor of one half. Use the same pairing on the selected places in case 1. Common radix rounding below is applied after this choice.

In both cases \(Z'\) is real, with \(2^{O(U)}\) summands. Factor each rank correction with an orthonormal first factor. Array entries are integer polynomials in the shared parameters, external scalars and rank factors, of degree at most \(d'=1+T(2+2\nu)\). Their log coefficient sums are \(U^{O(1)}\) by path counting. Parameter log magnitudes are \(m^{O(1)}\). Round \mbox{parameters} in conjugate pairs to \(s'=2^U\) binary fractional places. The error including all entries is \(\le2^{-s'+m^{O(1)}}\). Replace the radix in every signed expansion by a common indeterminate. The resulting Laurent coefficients are Gaussian integers fixed by conjugation, hence integers. Since each parameter uses \(O(s')\) digits, coefficient log norms are \(U^{O(1)}\). Evaluate at two, discarding all exponents below \(-m\). The tail costs \(\le2^{-m+U^{O(1)}}\). This gives the array \(Z\) on the required dyadic grid.

To quantify the last assertion, use one rounded parameter for every shared entry, reusing its signed expansion in all copies. Choose expansions of conjugates by conjugating the digits, including the sign of the imaginary part. For large \(m\), the integer bit length of any parameter is below \(s'\) since \(m^{O(1)}=o(2^U)\). Each monomial of degree at most \(d'\) then contributes coefficient sum at most \((4s'+4)^{d'}\) to the Laurent expansion. Its bit length is \(O(d'U)\). This bounds the low-exponent tail by a geometric sum, even after summing the coefficients of the original polynomials. The common Laurent functional is applied to the full array once, so its cost does not multiply by the number of shared parameters.

The last operation, applied after the common rounding, is a single linear functional on Laurent polynomials supported in \([-s'd',s'd']\). Interpolate the functional from \(2s'd'+1\) evaluations at nonzero arguments. Each evaluation preserves block sharing, rank factorizations and identical copies in each power. The resulting count is still \(2^{O(U)}\). The lack of a norm restriction in Lemma \ref{price} after this step is essential. To apply it, collect the absolute errors. Passage from Frobenius norm to the entrywise sum costs at most \(3U^{21}/4\) bits. In both cases
\begin{align*}
 \norm{Y-G-Z}_1 &\le 2^{-U^{50}+O(U^{21})}+2^{-Q_*/3+O(U^{21})}\\
 &\quad{}+2^{-2^U+m^{O(1)}}+2^{-m+U^{O(1)}}\\
 &\le 2^{-U^{49}}\le 2^{-F_*(F_*+2)}
\end{align*}
eventually, since \(F_*(F_*+2)=16U^{42}+8U^{21}\). This contradicts Lemma \ref{price}.
\end{proof}

\section{From character shifts to compressed chains}\label{sec:chain}
We adapt \cite[\S\S7--9]{LGK} and \cite[Propositions 3.4--3.7]{FW}. Put $\mathcal L=V^{\otimes k}$ of rank $b=d^k$. A full contraction uses a tensor $D_{\rm f}$ with $d^k$ scalar entries. Define
\begin{equation}\label{generalh}
 h=(\tau C^{-1})^{\otimes k}D_{\rm f}.
\end{equation}
For the original construction use $(C,D_{\rm f})=(C_0,e^{\otimes k})$. For the mixed argument at finite-place samples after a complex embedding use $(M_a,\mathsf D^{\rm full}_a)$. In the complex compression argument allow arbitrary $D_{\rm f}$, including zero, with $\|D_{\rm f}\|,\|C\|,\|C^{-1}\|\le m^{O(1)}$. The tensor is common to every full selection in the chain.
For an index \(m\) subgroup \(\mathfrak S\subset\mathcal L/N\mathcal L\), consider the columns
\begin{equation}\label{columns}
 [f](\lambda,u)=\exp(\tau f(\lambda)/N)\exp(u f(h))\pmod {u^m},
 \quad\lambda\in\mathfrak S,\quad f\in[0,N)^b\cap\Z^b .
\end{equation}
Call the system conditioned if it is a basis and the log norms in both directions are \(O(m\log m)\). This is required only for the original matrix at the distinguished embedding.

\subsection{Registers and common operators}
Use \(J=\lceil mR^{40}\rceil\), \(J'=\lceil mR^{20}\rceil\). A jet register carries a Taylor polynomial of total degree \(<J\) at each grid label. There are \(k\) groups of \(L\) registers. A selection takes at most one register in each group. For each full selection use one space (\ref{columns}). For a proper selection \(c\), including the empty selection, use the entire finite label module \(V^{\otimes|c|}/N\) and its own tensor of Taylor variables \(u_c\), truncating at combined proper degree \(J'\). The number of scalar proper variables, auxiliary dimension and total state dimension are
\begin{equation}\label{dimensions}
\begin{split}
 p_0&=(1+dL)^k-(dL)^k,\\
 H_0&=\left(N^d\binom{J-1+d}{d}\right)^{kL}N^{p_0}\binom{J'-1+p_0}{p_0},
 \qquad \cD=N^{bL^k} H_0 .
\end{split}
\end{equation}
In particular \(\log H_0=O_{d,k}(L^{k-1}X_{\rm sc}+L\log m)\). Indeed \(p_0=O_{d,k}(L^{k-1})\) and \(\log J,\log J'=O(X_{\rm sc})\). Hence \(\log\cD=O_{d,k}(X_{\rm sc}^{3k+1})=o(U)\). This is the reason for allowing the exponent of \(U\) to grow with \(k\). For \(k=12\) the log dimension has order \(X_{\rm sc}^{37}\). For sufficiently large $k$, a fixed exponent of 80 would fail. The new choice still gives \(U^c=o(R)\) for every fixed \(c\).

The character jet basis uses
\[
 \exp\bigl(\tau r(\theta+C^{-1}\xi)\bigr)\bmod(\xi)^J,
 \quad r=r_0+Ni,\quad r_0\in[0,N)^d\cap\Z^d,\quad i\ge0,\quad |i|_1<J.
\]
Here \(\theta\) ranges over grid labels divided by \(N\). After finite Fourier inversion and removal of the \(r_0\) exponential, the substitutions \(Y_j=\exp((\tau NC^{-1}\xi)_j)-1\) give the triangular basis \(\prod_j(1+Y_j)^{i_j}\). Exponential, logarithm, linear substitution and binomial inversion cost \(O(J\log m)\) log norm in either direction per register. In particular the powers of a truncated logarithm cost at most \((1+\log J)^{O(J)}\) before linear substitution.

Let \(r_c\) denote the tensor of selected register frequencies. On these character columns the desired two couplings multiply the selection variables by
\begin{equation}\label{couple}
 \exp\left(\pm\frac{\tau}{N}\sum_c r_c(\lambda_c)\right)
 \exp\left(\pm\sum_c r_c(\eta_c)\right),
 \quad
 \eta_c=\begin{cases}u_c h&c\text{ full},\\
 (\tau C^{-1})^{\otimes |c|}u_c&c\text{ proper}.
 \end{cases}
\end{equation}
For the actual algebraic operators \(\Theta^\pm\), use finite Fourier projectors to the residues \(r_0\), and for the second exponential replace the frequency contractions by one derivative in each selected register contracted against \(u_c D_{\rm f}\) for full, \(u_c\) for proper, and multiplication by the empty variable for the empty selection. Derivatives act on truncated representatives. The finite multiplier is scalar on each joint residue block and commutes with differentiation. The Taylor exponential truncates below \(T_\partial=J'+L^km\) since each power raises interpolation degree. For integral $D_{\rm f}$ a common denominator is \(N^{dkL}T_\partial!\). There are no period entries in \(\Theta^\pm\). Their log norms and joint size are \(mR^{O(1)}\) by the degree bound, polynomial frequencies and path counts. The discrepancy from (\ref{couple}) lands in the last \(T_\partial\) layers of at least one jet. Its normalized rank is at most \(kLdT_\partial/J\le R^{-18}\), by counting the lost monomials. Both operators obey the same log norm bounds in the two bases.

\paragraph{Contraction before differentiation.}
In joint register $j$ denote the ordinary partial derivatives by $\partial_{j,i}$. In a full selection $c=(j_1,\ldots,j_k)$ the differential term is
\[
 u_c\sum_{i_1,\ldots,i_k}(D_{\rm f})_{i_1\ldots i_k}
     \partial_{j_1,i_1}\cdots\partial_{j_k,i_k}.
\]
On untruncated character columns the sum acts by $u_c\,r_c(h)$ by multilinearity. There is no decomposition of the exponential into exponentials on single registers. This is one term of the exponent for the whole selection. Proper selections retain every derivative coordinate. In particular no corner has to be expressed as a multiple of a full direction.

For a polynomial $D_{\rm f}$ of fixed degree and fixed rational coefficients, if $c_0$ clears its coefficients, multiply the displayed denominator above by $c_0^{T_\partial}$. Degree in the parameters is at most $T_\partial\deg D_{\rm f}$. At polynomial-size integer nodes the coefficients of one differential step and the number of terms in this step have log magnitude $O_{d,k}(\log m)$ with constants also depending on the fixed polynomials. A product of $T_\partial$ steps costs $O(T_\partial\log m)$ bits. This also bounds log norms in the operator bases after the jet changes of basis, on enlarging to $mR^{O(1)}$. These estimates hold for both signs. The actual differential operators are formed in the fixed algebraic tangent coordinates. A change of grid labeling permutes base points and finite labels. It does not apply the label matrix to the tangent frame.
For the rank assertion fix a character column. For any composition of \(j\) of the indicated differential operators, no one register is differentiated more than \(j\) times. In each register the coefficients in degrees \(<J-j\) agree with differentiating the untruncated character, on which every derivative has the desired scalar eigenvalue. The simultaneous discrepancy is therefore in the sum of the top-layer output spaces, irrespective of the number of terms in the exponential. The fraction in a single register is bounded by
\[
 1-\binom{J-1-T_\partial+d}{d}/\binom{J-1+d}{d}
 \le dT_\partial/J .
\]
There is one residue projection per joint residue block, used only once since these projections are orthogonal idempotents commuting with the derivatives. Thus the denominator for the finite Fourier projection is also paid only once.

If an embedding acts on roots of unity by \(\kappa\) and the grid labels change by \(g\in\mathrm{GL}_d(\Z/N)\), finite frequencies become \(\kappa r g^{-1}\). Therefore relabel
\begin{equation}\label{relabel}
 \lambda_c\longmapsto \kappa^{1-|c|}g^{\otimes|c|}\lambda_c .
\end{equation}
The scalar unit preserves every full subgroup. The full group becomes \(g^{\otimes k}\mathfrak S\). This computation concerns residue projectors alone. Indeed, for $c$ of cardinality $j$,
\[
  (\kappa r g^{-1})_c\big(\kappa^{1-j}g^{\otimes j}\lambda_c\big)
       =\kappa r_c(\lambda_c)\pmod N.
\]
It includes the empty selection, whose label is multiplied by $\kappa$. The newly chosen character basis supplies its own integer frequency representatives. No congruence between old and new complex Taylor eigenvalues is asserted.

\subsection{Building the distinguished array}\label{build}
We use single-register shifts of integer step \(v\), \(\norm v_\infty\le m\). Suppose these have algebraic approximants of joint size and local log norms \(mR^{O(1)}\), equal to the character multipliers at the distinguished place up to normalized rank \(O(R^{-30})\) and operator norm \(2^{-mR^{C_*}}\) for a sufficiently large fixed \(C_*\). Section \ref{sec:shifts} proves this input.

For one full selection shift its frequencies by \(v_i\) on a subset of the \(k\) registers, apply the coupling with sign \((-1)^{k-\#\mathrm{subset}}\), then undo the shifts. Multiply over all subsets. By multilinearity every other selection misses a differenced register and cancels. The result multiplies by \([v_1\otimes\cdots\otimes v_k]\) on the chosen full register. A crossing of a residue cube costs rank fraction \(O_k(m/N)\) by counting boundary columns. For a coordinate covector \(f_0\) on \(\mathcal L\), a shift by \(u f_0\), \(|u|<N\), is a product of a bounded number of such words. Each signed base-\(m\) digit in position \(j\) uses the digit, \(j\) copies of \(m\) and \(k-1-j\) ones. Cyclic wrap on the cube of (\ref{columns}) adds rank fraction \(|u|/N\).

Assume conditioning. Fourier diagonalize these cyclic translations on the \(f\) labels. Put
\[
 n_1=\lfloor\log(N/R^{20})\rfloor,\quad
 \nu=bL^k n_1,\qquad d_0=H_0\lfloor N/2^{n_1}\rfloor^{bL^k}.
\]
In each label coordinate retain the same number \(\lfloor N/2^{n_1}\rfloor\) of grid values in every dyadic interval of length \(2^{-n_1}\). The endpoint maps insert and extract the retained basis. The initial bits in all coordinates form the word and the other indices form the data. Thus
\[
 0\le\log\cD-\nu-\log d_0=O(bL^k R^{-20}),\qquad \nu+\log d_0\le U/2
\]
eventually by (\ref{dimensions}).

For a bit test convolve each half-interval indicator with the normalized probability kernel proportional to \(\cos^{2\lfloor R/2\rfloor}(\pi x)\) on the circle and evaluate at the appropriate dyadic dilation. The normalizing integral is \(\gg R^{-1/2}\). The Gaussian tail beyond \(R^{-1/3}\) is \(\le2^{-cR^{1/3}}\). The dilated Fourier sums have fewer than \(3R\) terms, coefficients bounded by one and frequencies \(\le N/R^{19}\) in absolute value. Reset the values within the indicated width of each jump to exact indicators. On the full grid this costs normalized rank \(O(R^{-1/3}+2^{n_1}/N)\) by interval counting. The two tests are complementary probabilities. On each retained column the mass at the correct word is at least \(1-\nu 2^{-cR^{1/3}}\). Even the total entrywise error is negligible after multiplication by \(2^{\nu}d_0\).

We spell out the order of repair. Remove the low-rank pieces of the shifts and replace the truncated couplings by the ideal ones, accounting for the differences by telescoping in rank. The normalized rank per station including wraps and jump corrections is at most
\[
 O_k\big(R(R^{-30}+R^{-18}+m/N+R^{-19})+R^{-1/3}\big)\le R^{-1/4}.
\]
The remaining tiny norm errors telescope through bounded-length words with log norms at most \(mR^{C_1}\), where \(C_1\) depends only on ideal operators, bases and conditioning. Choose \(C_*>C_1+3\). Factor the negative of the aggregate rank error and round its factors, the endpoints and Fourier coefficients to Gaussian dyadics at a still higher precision \(mR^{C_2}\). This precision can pay for the actual discarded matrices, all of log norm \(mR^{O(1)}\). The factors preserve the rank bounds under every embedding. The final norm comparison uses the intended tests and costs \(O(UmR^{C_1}+U)\) bits in the chain. This gives a tensor \(\cT\) of negligible relative error at the distinguished embedding. Its joint size and receiving log norms are \(mR^{O(1)}\), as there are \(O_k(UR)\) occurrences and path counting costs \(O_k(U^2)\) bits per entry. Every station is a sum of at most \(3R\) scalar multiples of bounded-length words and one negligible-rank correction.

\paragraph{Stronger error bound for this construction.}
For the specific chains above, the relative error at the distinguished place is in fact
\(\le 2^{-U^{50}}\) eventually. Indeed \(R^{1/3}/U^{50}\to\infty\), so the bit-test error remains that small with room to spare after the \(2^\nu d_0\) column count. The norm and rounding errors at the stations, including telescoping and dimension losses, are \(O(2^{-m})\) by the choice of exponents. This upgrade applies to the output of the construction, not to an arbitrary input with negligible relative error.

The stronger estimate just proved is the input to both cases of Proposition \ref{trace}. In particular the reset near the jumps must be implemented in the station corrections. Simply discarding a small fraction of endpoint columns would not give the required absolute precision.

\paragraph{Why one correction per station suffices.}
For clarity, fix a symbol and work in the original basis. Let $A$ be the station before rounding the scalar coefficients and before its rank correction. Write $B$ for the same sum of words with the rank errors removed, including those of the couplings. Let $B_0$ replace the remaining tiny errors by zero. In the character basis the ideal translations give the intended cyclic shifts on every column except the union of the wrap and face sets counted above. Let $C$ implement the cyclic tests with all near-jump values reset. Then
\[
 A-C=\underbrace{(A-B)+(B_0-C)}_{\mathcal R}
             +\underbrace{(B-B_0)}_{\mathcal E}.
\]
Here $\mathcal R$ has the stated small rank by telescoping. This includes boundary columns transported by all preceding factors, since left and right multiplication never increase rank. The term $\mathcal E$ uses only ideal factors and tiny errors. In particular its norm estimate never multiplies by the norm of a removed rank term. Insert a factored approximation to $-\mathcal R$ in the station, rounding its two factors at the higher precision. The separate rounding of scalar coefficients acts on the original words, whose norms have already been bounded before choosing that precision. Under every embedding the inserted product still factors through the same number of columns. This gives the reset on the whole retained space to the claimed accuracy while keeping the correction admissible elsewhere.

\paragraph{Absolute precision and the order of choices.}
Here are explicit margins for the estimates above. Let \(H=mR^a\) dominate the log norms of all ideal factors in the original basis, including the basis changes and the endpoint maps. Increase \(a\) to include the log state size, \(\log R\), and fixed word lengths. These bounds precede any algebraic approximation. Request \(H R^4\) bits from the character approximation. In the station comparison \(B-B_0\), telescoping each word costs at most \(O_k(H+\log R)\) bits, hence the small-norm term is bounded by \(2^{-HR^4/2}\). Products that also contain a rank defect have already been included in \(A-B\). In particular one never estimates the product of a tiny error and an unconstrained rank error by the tiny error alone.

Now take \(H'=mR^{a'}\ge H\) dominating the actual word factors, the unrounded rank differences and their two factors. Such a bound follows from Section \ref{correction} and a singular-value factorization. Round each factor, scalar and endpoint to \(H'R^4\) bits after the binary point. Their products incur at most \(O_k(H'+\log R)\) bits of loss per station. Every repaired station therefore differs from its ideal test by at most \(2^{-HR^4/3}\), and its full log norm is \(O_k(H)\). Across the whole array, telescoping the \(O(U)\) stations and taking an entrywise sum loses at most \(O_k(UH+U)\) bits. Since \(U^c=o(R)\) for every fixed \(c\), the residual is \(O(2^{-m})\). The separately estimated probability tails are bounded after the entrywise sum by
\[
  2^{O(U)}\,\nu\,2^{-cR^{1/3}}=o(2^{-U^{50}}).
\]
The norms of complete arithmetic operators away from this embedding need only the larger \(mR^{O(1)}\) bound. Their algebraic denominators are common across matrix entries by dyadic rounding and the joint bounds in Section \ref{correction}.

\subsection{Localization and the compressed images}\label{compress}
For a rational subspace \(W\subset\mathcal L_\Q\) let \(W_N\) be the image of its saturated lattice modulo \(N\), and \(B(W)\) the smallest maximum sup norm of a basis of that lattice. Write
\[
 d_W(\mathfrak S)=[\mathcal L/N\mathcal L:\mathfrak S+W_N].
\]
We give the other half of the chain argument. Here \(\mathfrak S\) denotes the subgroup after relabeling. No conditioning in the new basis is assumed.

\begin{prop}\label{compressed}
Allow the arbitrary tensor in (\ref{generalh}). Use the full variable list of Section~\ref{sec:chain}, the endpoint format in Section~\ref{sec:obstruction} and the station format of Section~\ref{build}. The frozen correction factorizations need only retain negligible relative rank and the stated log bounds.
Take a chain of the preceding form with common comparison \(C\). Suppose each shift, up to an additional correction of normalized rank \(O(R^{-30})\), acts on its own jet register by the jet of \(G(\theta+C^{-1}\xi)\) on good grid blocks. Assume \(G\) holomorphic with log bound \(PR^{O(1)}\) on a complex neighborhood of width \(c\rho,\ \rho=R^{-B_1}\), of the good real cube. Require the omitted region including the boundary, enlarged by \(4\rho\), to have grid fraction \(\le R^{-40}\). Allow arbitrary omitted blocks with log norms \(PR^{O(1)}\). Assume the complete operators, coefficients and endpoints have log norms \(PR^{O(1)}\) in the original basis, fixed before the desired approximation precision. If for some \(W\) of dimension \(w>0\)
\begin{equation}\label{criterion}
 B(W)=D^{o(1)},\qquad \dist(h,W_\C)\le2^{-m^4},\qquad d_W(\mathfrak S)\ge D,
\end{equation}
then the chain has compressed models within absolute Frobenius error \(2^{-PR^{C_*}}\) for every fixed \(C_*>0\).
\end{prop}

\begin{proof}
\emph{Common frequency boxes.}
For accuracy exponent \(C_2\) take \(Q=\lceil PR^{C_3}\rceil\) so that the log bound \(H\) of the functions satisfies \(H+PR^{C_2}+J\log m=o(Q)\). Smooth the indicator of the region farther than \(2\rho\) from the omitted set and boundary by \(Q\) convolutions with a smooth probability kernel supported in a cube of radius \(\rho/(2Q)\). Put each derivative on a separate kernel. Multiplying by \(G\) and extending periodically gives order-\(j\) derivative bounds \(2^H(C'Q/\rho)^j\) for \(j\le Q\) by Cauchy and Leibniz. Integrate by parts in the coordinate of largest frequency. For dyadic shells \(2^s L_{\rm cut}<\norm u_\infty\le 2^{s+1}L_{\rm cut}\), \(L_{\rm cut}=\lceil C''Q/\rho\rceil\), the log error in a jet coefficient is bounded by
\[
 H+O((J+d)\log m)+Q\log(C'/C'')-s(Q-J-d).
\]
This includes shell counts and the cost of the factors \(C^{-1}\). For large \(C''\) the total tail is at most \(2^{-Q}\) per coefficient. On the interior where the cutoff is one the real derivatives are the holomorphic jets. First replace only these blocks, paying the small norm error. Using the Fourier polynomial everywhere then costs the omitted rank. The full Fourier multiplier has log norm \(\le H+O((J+d)\log m)\).

Partition each frequency cube of side \(N\) into boxes of side lengths between \(L_{\rm cut}R^{40}\) and \(3L_{\rm cut}R^{40}\), possible since \(L_{\rm cut}R^{40}=m^{1+o(1)}=o(N)\). Only columns within \(L_{\rm cut}\) of the faces can leave their box under \emph{any} retained Fourier mode. This costs rank fraction \(O_d(R^{-40})\) for the sum. The partition is common to all occurrences on a register. The retained block diagonal is bounded by the norm of the Fourier multiplier in the jet character basis. The basis change adds only \(O(J\log m)\) log cost per register.

To specify the boxes in the jet basis, fix the vector $i$ in $r=r_0+Ni$ and partition the translated frequency cube $Ni+[0,N)^d$ with integer endpoints. On an interior column each retained mode $u$ gives exactly the column $(r_0+u)+Ni$ in the same box, by multiplication of truncated exponentials. A single face set works for all the modes. On a face column no assertion about the new $i$ is needed. If $A$ is the multiplier in these coordinates and $P_B$ the coordinate projections, $A-\sum_B P_B A P_B$ therefore vanishes on every interior column. The direct sum has norm at most $\|A\|$ in these coordinates. This is a bound on the number of input columns, independent of the number of modes.

\emph{Order of approximation.}

Write $B_0=PR^{a_0}$ for a bound on the logarithms of one plus the norms of the complete inputs, including coefficients, endpoints, and the fixed station corrections. Increase $a_0$ in advance to dominate the original basis changes and $\log\cD$. We can take $B_0=m^{1+o(1)}$. Here and below the exponent in $R$ is fixed before specifying the requested error. Select
\[
 B_1'=PR^{a_1},\quad a_1>\max(a_0,C_*)+4,\qquad
 Q=\lceil PR^{C_3}\rceil,\quad C_3>a_1+4
\]
in the preceding construction, enlarging $C_3$ for the analytic bound. Add the Fourier error on the good interior blocks to the complete shift, keeping all other blocks and its arithmetic correction. The norm change is at most $2^{-B_1'}$ after the jet dimension loss. The new shift differs from the full Fourier multiplier only by the old rank correction and the omitted rows. Keeping its box diagonal adds just the common face-column rank. This does not require a small norm for the discarded rows.

\paragraph{Perturb only the ideal coupling.}
For the original character basis write $I^\pm(h)$ for the ideal multipliers in (\ref{couple}), transported to the original basis. We choose one $h'\in W_\C$ with $\|h'-h\|\le2^{-m^3}$ below. In a fixed frequency block let $A,A'$ be the two signed Taylor exponents as multiplication matrices. They have norm $m^{O(1)}$ and $\|A-A'\|\le m^{O(1)}\|h-h'\|$, since the monomial shifts have norm at most one, $L^k$ is polylogarithmic, and all frequencies are polynomially bounded. The finite phase is unchanged. The common nilpotence cut is $T_\partial$. Telescoping powers gives
\[
 \Big\|\sum_{j<T_\partial}\frac{(A')^j-A^j}{j!}\Big\|
 \le T_\partial^2(1+\|A\|+\|A'\|)^{T_\partial}\|A-A'\|.
\]
Taking the direct sum and paying $O(kLJ\log m)$ bits for the global jet basis gives a Lipschitz loss of $mR^{O(1)}$ bits. Thus replace each \emph{complete} coupling by
\[
 \widehat\Theta^\pm=\Theta^\pm+I^\pm(h')-I^\pm(h).
\]
This changes its norm by at most $2^{-m^2}$ in the sense of a bound on the difference. Exactly $\widehat\Theta^\pm-I^\pm(h')=\Theta^\pm-I^\pm(h)$ has the old small rank. Even if $h=0$, the perturbation need not lift to a pure tensor or a new algebraic sample.

\paragraph{Closing absolute errors in the original basis.}
Use $\varepsilon_0=2^{-B_1'}+2^{-m^2}$. The norm of either complete input is at most $2^{B_0}+1$. In a word of length at most $l=l(k)$ telescoping loses a factor of at most $l(2^{B_0}+1)^{l-1}$. Sum the at most $3R$ weighted words and leave the frozen correction unchanged. Each station has norm at most $2^{C_k B_0}$ and changes by at most $2^{C_k B_0}\varepsilon_0$ for a fixed $C_k$. Across the stations the output Frobenius error is therefore at most
\[
 2^{(3\nu+2\log d_0)/2}\nu\,2^{C_k'(\nu+2)B_0}\varepsilon_0
 \le 2^{-PR^{C_*}}.
\]
Here $\nu\le U$, $U^c=o(R)$ for every fixed $c$, and $B_1'=o(m^2)$. This is the last output approximation. All subsequent changes of basis are exact, with both endpoints transformed. For example a product $E_{\rm out}A_l\cdots A_1 E_{\rm in}$ uses $E_{\rm out}S$, $S^{-1}A_j S$ and $S^{-1}E_{\rm in}$. Padding uses an inclusion and left inverse. All later differences are retained as rank corrections, including their terms in products. The inverse Vandermonde of log norm $O(m^4)$ is never applied to an error still to be bounded.

\emph{Recentering.}
In a product of boxes write each frequency \(r_j=\rho_j+\Delta_j\) relative to its integral corner. For both finite labels and Taylor arguments use the triangular transformation
\[
 \eta'_q=\sum_{c\supseteq q}\rho_{c\setminus q}\mathbin{\lrcorner}\eta_c,\qquad
 \sum_c r_c(\eta_c)=\sum_q\Delta_q(\eta'_q).
\]
Use the ideal multiplier at $h'$ throughout. Work separately on each product of register boxes. A slot contraction is the linear evaluation of the missing factors against the indicated corner covectors. The identity follows by expanding the tensor product $\bigotimes_{j\in c}(\rho_j+\Delta_j)$. For the inverse substitution, a fixed term from $c$ in slot $q$ has coefficient
\[
 \sum_{q\subseteq t\subseteq c}(-1)^{|t|-|q|}=\mathbf1_{q=c}.
\]
Every intermediate $t$ is a selection, including the empty one when appropriate. This expansion holds on the full tensor space. The proper Taylor coordinates are obtained by conjugating this triangular change with their invertible comparison matrices in (\ref{couple}). At full selections the variable is scalar and unchanged. No inverse to $v_c\mapsto v_ch'$ is used.

For example at $k=2$ a full matrix $H$ contributes $vH\rho_2^\tr$ to the first singleton, $vH^\tr\rho_1^\tr$ to the second and $v\rho_1 H\rho_2^\tr$ to the empty slot in frequency coordinates. Both singleton coordinates must be vectors. Dropping the second component, or using $h$ in these terms and $h'$ for the full term, breaks the identity. For finite labels do the same transformation over $\Z/N$ on the actual labels, with each full label fixed and all proper translations allowed. Pullback on functions uses this permutation in the same direction as the Taylor pullback. Both changes depend only on the register boxes and the common tensor. They commute with every localized main register shift because it stays in its box and acts trivially on the selection spaces. One may use the same $h'$ at all stations and with both signs, since its choice below depends on the common $W$ and the full interpolation boxes only. In particular it does not depend on the product of register boxes. The remaining full frequencies satisfy
\[
 f=\pm\Delta_c,\qquad \norm f_\infty\le(PR^{O(1)})^k=ND^{2a_*k+o(1)} .
\]

\paragraph{An exact quotient for recentering.}
Write \(y\) for the \(p_0\) proper variables and \(v\) for the \(L^k\) scalar full variables. In the common Taylor space
\[
 \mathcal A=\C[y,v]/\big((y)^{J'},(v_i^m)_i\big)
 \ \xrightarrow{\ \pi\ }\
 \mathcal B=\C[y,v]/\big((y,v)^{J'},(v_i^m)_i\big)
\]
use canonical representatives, and write \(T\) locally for the substitution \((y,v)\mapsto(Ay+Bv,v)\) from the corner formula with the indicated coordinate changes. On \(\mathcal A\) it is an invertible linear operator on representatives, since proper degree cannot increase and the full-power ideal is preserved. It need not be a ring map. On \(\mathcal B\) it is an algebra automorphism \(\bar T\), since total degree is preserved, and \(\pi T=\bar T\pi\). With \({\cal M}_r\) multiplication by the original Taylor factor and \({\cal M}_\Delta\) by the centered one, we can use the subset identity on this quotient.

To see the need for the quotient, take a single proper variable $y$ and one full variable $v$, with $J'=m=2$, and substitute $y\mapsto y+v$. In $\mathcal A$, $y^2=0$ whereas $(y+v)^2=2yv$. The proper cut is not invariant under the untruncated substitution. On representatives the inverse works nevertheless. Substitution never raises proper degree, and discarded multiples of $v_i^m$ remain such multiples on substituting back. On the quotient $\mathcal B$ the mixed term also dies. Thus, using the algebra map on $\mathcal B$,
\[
 \pi\big(T^{-1}{\cal M}_r T-{\cal M}_\Delta\big)=0.
\]
The convention is \(r(\eta)=\Delta(T\eta)\) for the summed contractions. The exponential truncations agree in the quotient because all discarded degrees vanish there. This calculation uses the perturbed \(h'\) throughout, also in the translations into the proper slots.

Put \(F_{\max}=L^k(m-1)\). A monomial in the kernel of \(\pi\) has proper degree at least \(J'-F_{\max}\). Thus
\[
 \frac{\dim\ker\pi}{\dim\mathcal A}
 \le 1-\frac{\binom{J'-1-F_{\max}+p_0}{p_0}}{\binom{J'-1+p_0}{p_0}}
 \le \frac{p_0F_{\max}}{J'}\le R^{-18}.
\]
This is one bound on a common output space for the entire multiplier. The same fraction applies to the direct sum of box products. We use the quotient only to bound the discrepancy and retain the original product dimensions in all subsequent basis changes.

\emph{Repeated blocks.}
Let \(T_W=\mathfrak S\cap W_N,\ d'=d_W(\mathfrak S)\). Counting gives \(m|T_W|=d'N^w\). Use coordinates in the chosen saturated basis of \(W\). On a coset \(\lambda_0+T_W\) take columns
\[
 E_\nu(\lambda,u)=\exp(\tau\nu(\lambda)/N)\exp(u\nu(h'))\pmod{u^m},
 \qquad \lambda\in T_W,\quad\nu\in\Z^w.
\]
A translation by \(f\) sends \(\nu\) to \(\nu+\bar f\) times \(\exp(\tau f(\lambda_0)/N)\), with \(\bar f\) the restriction to the basis. Each cube of side \(N\) supplies \(N^w/|T_W|\) extensions per character of \(T_W\). Thus \(d'\) disjoint cubes translated by multiples of \(N\) give exactly \(m\) nodes per character.

Group the cubes into boxes of side \(q'N\), \(q'=\lfloor D^{1/(2w)}\rfloor\), with \(J_0=\lceil d'/(q')^w\rceil\) boxes and at most one incomplete. Place the boxes consecutively along one axis. All coordinates are polynomially bounded since \(d'\le m\). We give a simultaneous deterministic choice of the perturbation used above. In the chosen basis write \(z\) for the orthogonal projection of \(h\) onto \(W_\C\) in lattice coordinates. Its entries are polynomially bounded by a nonzero integral minor and the basis bound. Let \(B\ge1\) bound all frequency coordinates in the boxes, and take \(t=(1,b',\ldots,(b')^{w-1})^\tr\) with integer \(b'>4B+1\) of polynomial size. For every distinct pair \(\nu,\nu'\), the integer \((\nu-\nu')(t)\) is nonzero by the leading nonzero digit. Among
\[
    z+j\,2^{-2m^3}t,\qquad 1\le j\le 1+\#\{\text{unordered distinct frequency pairs}\},
\]
each pair excludes at most one candidate by the condition that its difference have modulus below \(2^{-2m^3-2}\). There are only polynomially many candidates. A surviving choice gives \(h'\) within \(2^{-m^3}\) of \(h\) by (\ref{criterion}), including the cost of returning to ambient coordinates. It works across all cosets and all boxes. The nodes themselves are polynomially bounded. Fourier inversion on \(T_W\) and Lagrange interpolation, including factorial scaling, cost \(O(m^4+m\log m)\) log norm per full selection. This conversion is made only after the last absolute error estimate.

Pad missing positions by zero, extending actual operators and endpoints by zero. Replace translations by cyclic shifts inside the complete boxes. Since \(\norm{\bar f}_\infty\le bB(W)\norm f_\infty\), the fraction lost at a full selection, charging the entire last box when needed, is bounded by
\[
 O\left(\frac{D^{2a_*k+o(1)}}{q'}+\frac{(q')^w}{d'}\right)\le D^{-1/(3w)}.
\]
Indeed \(2a_*k=1/(50b)\) and \(w\le b\). Extend main register shifts by the identity on padded interpolation coordinates. Even for an empty word the padding error is bounded in normalized rank by \((1+D^{-1/2})^{L^k}-1\). These fractions remain negligible through \(O_k(RL^k)\) occurrences.

The boundary count here is on \emph{columns}. For a fixed tuple of register frequencies the full translation is a single prescribed shift on each full selection. The coset scalar is independent of the box index. A nonwrapping column inside a complete box gives precisely the next basis column by the exponential identity, without using a bound for the inverse Vandermonde. The face counts are uniform on the register frequencies and hence sum with their direct-sum weights. Padding can be performed on each full selection before taking the product. The extra states have zero endpoints and are killed by the extended actual matrices. Giving them the prescribed main action changes only that small fraction in rank. Conjugating and multiplying do not increase the ranks of the transported error terms. The common box partition is what makes the remaining register actions independent of the inactive index across the entire chain.

Fourier transformation inside each box leaves mode and coset dependence independent of box number. All main actions now have common active, inactive and auxiliary sizes
\[
 A_0=\bigl(|\mathfrak S/T_W|(q'N)^w\bigr)^{L^k},\qquad I_0=J_0^{L^k},\qquad H_0\ \text{of (\ref{dimensions})}.
\]
The first dimension test follows from the retention and padding ratios. For the second,
\[
 \log I_0\ge \tfrac12 L^k\log D,\qquad
 \log d_0+\log H_0=O_k(L^{k-1}X_{\rm sc}+L^k\log R)=o(\log I_0).
\]
Their difference divided by \(\log U\) tends to infinity. The full operators have log norms \(m^{O(1)}\) in these bases. The main parts do as well by the localized shifts, proper Taylor exponentials and cyclic permutations. Hence their differences have the required bounds. This proves the proposition.

For precision on the last norm assertion, after each substitution on representatives a monomial of degree at most $J'+L^k m$ has coefficient sum bounded by $(m^{O(1)})^{J'+L^k m}$, since the triangular inverse uses the negative corners and has polynomial entries as well. Including dimension costs, the two directions have log norm $mR^{O(1)}$. For the full-selection basis changes multiply the per-selection log bound by $L^k$. Direct sums take maxima. Thus every transformed complete station and endpoint has log norm $m^{O(1)}$. A main station has that bound separately from its word description using localized shifts, proper Taylor factors and cyclic shifts. Define the correction as the exact difference of these two bounded matrices. Its rank is bounded by the sum of the transported defect ranks, using telescoping of products. In normalized form one can use
\[
 O_k\!\left(R^{-1/4}+R\big(R^{-18}+R^{-30}+R^{-40}
                +L^k D^{-1/(3w)}+L^k D^{-1/2}\big)\right).
\]
The first term includes the frozen station repair. This is negligible. A factorization with orthonormal first factor bounds both factors in the later rounding. No station error has been thrown away.

\end{proof}

\section{Realizing shifts on the elliptic grid}\label{sec:shifts}
Work in the algebra of the generators
\begin{equation}\label{generators}
 x,\quad X_i,\quad y_i,\quad b_i,\quad (X_i-X(R_j))^{-1},\quad Y_{ij}^{\pm1}
\end{equation}
in the indicated slots. Count inverses as single generators. An expression has coefficient bound \(H\) if a common positive integer of log at most \(H\) clears its coefficients and all their complex absolute values are \(\le2^H\). The algebraic frame in Section \ref{sec:labels} differentiates each generator to a fixed polynomial in the generators.

\subsection{Approximating the characters}\label{sec:approx}
On each auxiliary factor the only additional generators are \(X_\circ,y_\circ,b_\circ\). They have only the origin as a possible pole over the base. In the character factorization use \(B'_\circ=B_\circ\) with the empty product of theta quotients, since there are no toric extensions in that slot. Its scalar factor is elliptic by the same period calculation. The extra component of the first column of \(C_{\rm an}\) is zero. The choice of comparison direction affects full couplings only.
We give the approximation argument of \cite[Lemma 4.1]{FW} in our notation. For any fixed \(B,C_*>0\) and step \(\norm v_\infty\le m\), multiplication by the jet of a polynomial in (\ref{generators}) of degree and coefficient bound \(mR^{O(1)}\) approximates the corresponding character shift to \(2^{-mR^{C_*}}\) in operator norm outside a common exceptional fraction \(\le R^{-B}\). The polynomials may have one common Gaussian dyadic denominator.

Indeed put \(\rho=R^{-B-10}\). For each fixed \(x\), elliptic projections are translates of full torsion grids with equal multiplicities. Exclude tubes of radius \(8\rho\) about the finitely many polar points in each projection. Their fraction is \(O((\rho+1/N)^2)\) by counting fundamental parallelograms. On complex neighborhoods of width \(c\rho\) of retained labels all generators are \(\rho^{-O(1)}\), using bounded lifts in the period coordinates and fixed pole orders.

In the analytic coordinates write the row \(\tau v C_{\rm an}^{-1}\) as \((A_0,(A_i,B_i),(h_{ij}))\). Its entries are \(O(m)\), and \(h_{ij}\in\Z\) by the toric periods. Put \(B'_i=B_i+\sum_{j\ge i}h_{ij}q_j\) with the fixed complex logs. The character factors as
\begin{align*}
 e^{\tau v\theta}
 &=e^{A_0 x}\prod_{i\le j}Y_{ij}^{h_{ij}}\prod_i e^{B'_ib_i}L_i(z_i),\\
 L_i(z)&=e^{A_i z+B'_i\zeta(z)}
 \prod_{j\ge i}\left(s(q_j)\frac{\sigma(z+q_j)}{\sigma(z)\sigma(q_j)}\right)^{-h_{ij}} .
\end{align*}
The function \(L_i\) is elliptic since the period pairs act trivially on the character and the extracted factors. It is holomorphic off \(O,-R_j\), with log modulus bounded above by \(O(m/\rho)\) outside radius \(\rho\). The Laurent coefficient of order \(-r\) at \(u\) is bounded by \(2^{O(m/\rho)}\rho^r\). Match simple parts using \(\zeta(z-u)-\zeta(z)+\zeta(u)\) and the residue sum. For higher parts use
\[
 \frac{(-1)^{r-2}}{(r-1)!}\wp^{(r-2)}(z-u).
\]
The series converges normally away from the finite set by using smaller circles. Subtracting principal parts near a pole gives a regular remainder by the same estimate on \(\wp(z)-z^{-2}\). The remaining entire elliptic function is constant, bounded by evaluating away from the poles. Truncation at \(L_0=\lceil mR^{C_0}\rceil\) costs \(\le2^{O(m/\rho)-L_0}\) outside radius \(4\rho\) by Cauchy on discs of radius \(2\rho\). The two kinds of ordinary exponentials outside \(L_i\) have the same tail estimate by doubling an auxiliary scalar.

Addition formulas and (\ref{der}) express the truncations in the generators with degree \(O(L_0)\) and log coefficient sums \(O(L_0\log(2L_0)+m/\rho)\). Round the expanded coefficients to Gaussian dyadics with \(\lceil1+L_0(\log(2m))^2\rceil\) fractional bits. This dominates the log monomial growth \(O(L_0\log(1/\rho)+\log L_0)\). Choose \(C_0\) so \(m/\rho+mR^{C_*}+J\log(m/\rho)=o(L_0)\). Cauchy for tangent derivatives now gives the desired operator accuracy including the polynomial jet dimension. All polynomial expressions retain log bounds \(mR^{O(1)}\) on the analogous complex neighborhoods after conjugation over \(F\).

For the simple parts one uses the displayed zeta difference only at $u\ne0$. It has residues $1,-1$ at $u,0$, so the residue sum also matches the principal coefficient at the origin. For the other terms one may first express $\wp(z-u)$ by the chord formula and then differentiate in the fixed algebra. The approximation is in the algebraic frame, since the map from analytic to algebraic tangent coordinates is a fixed linear change. In particular it need not be recomputed at a later sample.

\subsection{One row and the exceptional sets}\label{sec:row}
The preceding degree bound does not give a joint height bound by summing over the whole grid. We record the simultaneous argument of \cite[\S5]{FW}.

\begin{lemma}\label{row}
For one grid point off the polar loci the weighted height of the tuple (\ref{generators}) is \(O(1+\log N)\). Among rows with fixed \(x\) and pairwise distinct projections in each factor, at every place remove at most a fixed number \(c\) of rows. On the remaining rows a common local log bound is
\[
 C_v+\begin{cases}C\log N&v\mid\infty,\\
 C\llog |N|_v^{-1}&v\nmid\infty,\end{cases}
\]
where the \(C_v\) come from finitely many places of the fixed base field.
\end{lemma}
\begin{proof}
The affine kernel of \(\widetilde G\to E^{s_E}\) is split additive times split multiplicative. Choose algebraic sections on a finite Zariski open cover. Over almost all places use inverse images by reduction of a cover on the integral model. Elsewhere take compact subdomains at infinity or a finite affinoid refinement at finite places, subordinate to this cover. On domains where the three base points lie in their specified sets, differences of the form \(s_1(P)+s_2(Q)-s_3(P+Q)\) have bounded additive coordinates and bounded multiplicative coordinates and inverses. Indeed the differences are regular into the affine kernel on the relevant opens. They are integral with unit multiplicative coordinates away from a fixed set. The bounds hold uniformly over extensions by using the domains over completed algebraic closures.

Here is a uniformity argument at the exceptional places. In a fixed projective embedding refine the section cover to finitely many principal opens \(D_+(g_i)\) defined by homogeneous forms. For normalized coordinates choose \(i\) with \(|g_i|\) bounded below by a positive place-dependent constant. Indeed powers of each coordinate belong to the ideal generated by the \(g_i\) modulo the equations of the projective variety. Evaluating these identities proves the assertion over all finite extensions at once. On the graph of addition the regular functions above are quotients of multihomogeneous forms by powers of the three selected denominators, by localization on the corresponding product of principal opens. This gives uniform upper bounds, also for inverse toric functions. All constants can be taken integral with unit denominators away from a fixed finite set. The same argument applies to coefficients on a section after clearing the prescribed polar divisors on a further finite trivializing cover.

Measure each lifted point relative to a section. Under repeated addition the additive error grows at most linearly at infinity and is bounded by the maximum single error at finite places. The errors in the logs of the multiplicative absolute values grow at most linearly at every place. Compare \([N]Y'=[a]\mathcal P_0\) and divide by \(N\), using \(a<N\). Thus the additive log norms cost \(C_v+\llog|N|_v^{-1}\) and the absolute logs of the toric coordinates cost \(C_v\). The coefficients in the generators on each local trivialization have poles only over fixed base divisors. Clearing those poles bounds the remaining cost by constants plus a fixed multiple of the sum of local abscissa heights \(\tfrac12\llog|X(P_i'-D')|_v\), for the variable base projections \(P_i'\) and the finitely many poles \(D'\) in the factor. This follows from the local equations of the origin and integral models outside a fixed set. The weighted sum of each such local height differs from the canonical height by \(O(1)\). The relation \(\widehat h(P_i')=(a/N)^2\widehat h(n_0R_i)\) and translation by fixed points bound these heights. Finally \(h(a/N)\le\log N\).

For the individual auxiliary projection the canonical height is zero. Its exact formula on nonzero torsion is \(b_\circ=b(T_\circ)\), with the abscissa and ordinate unchanged. Equation (\ref{chord}) gives the same height estimate even without the choice of local sections. Thus the row argument adds at most a fixed number of exceptions. For the primary projections the polar divisors used here lie over \(O,\pm R_j\). On a local section a bounded multiple of a local equation of each such divisor clears the poles of the finitely many generators. The constants are uniform by a finite cover and spreading out.

For a fixed \(a\) distinct projections differ by nonzero \(N\)-torsion. At infinity their separation is \(\gg1/N\). Over a finite place the formal group of an integral long equation has no nonzero \(N\)-torsion where the parameter has absolute value \(<|N|_v\), by strict dominance of its linear term in \([N]\). This ball is a subgroup. Thus at most one projection per pole can be closer than these bounds. The assertion follows, allowing exact poles among the exceptional rows.
\end{proof}

Set every block at an exact pole of any generator to zero, for all shifts simultaneously. Iterating the algebraic derivations on a polynomial of degree \(B_1\) and coefficient bound \(H_1\) raises degree by a bounded amount per step, multiplies the coefficient sum by at most \(O(1+B_1+J)\) per step and introduces a fixed denominator per step. Divided derivatives cost at most a common \(J!\). Hence a row block \(D_i\) of jet multiplication has height at most
\[
 H_2=O\big(H_1+(B_1+J+1)\log(2+N+B_1+J)\big)=mR^{O(1)}.
\]
Off the exceptional rows the local log bounds \(b_v\) can be chosen with archimedean maximum plus weighted finite sum \(\le H_2\) after enlarging the constant. At each receiving place itself \(b_v=mR^{O(1)}\) because the initial coefficients are fixed-field dyadics and \(p\nmid N\). A weighted average alone would not suffice.
These estimates apply to \emph{the tuple of all shifts on each row}. The degree, coefficient sums and denominator in Section \ref{sec:approx} are uniform, with the same dyadic denominator. In each local bound take the maximum before summation, using the same tuple of generators, the same factorial and the same polar loci. Only then take the weighted sum over places. The number of shifts never multiplies $H_2$.

\subsection{A common correction on the right}\label{correction}
Write $\mathsf{D}_\lambda$ for the uncorrected block diagonal of jet matrices of the polynomial of step $\lambda$, with exact pole rows zero. We will use a factor of the construction of \cite[Lemma 5.4]{FW} throughout, including at the receiving places.
\begin{lemma}\label{right}
There is a single matrix $\Pi$ over $K$ such that, writing $A_\lambda=\mathsf{D}_\lambda\Pi$,
\[
  \frac{\operatorname{rank}(\Pi-I)}{n}\le R^{-41},\qquad
 \mathrm{size}\big(\Pi,(A_\lambda)_\lambda\big)\le mR^{O(1)} ,
\]
where $n$ is one register dimension. At every $v\mid p$ the same bound holds for the local log norms themselves. In fact $\Pi$ is integral at every finite place away from two. The matrices $A_\lambda$ can serve directly as the initial shifts of Section \ref{build}.
\end{lemma}
\begin{proof}
Fix the numerator of a grid point. Translate by an $N$-torsion element having exact order $N$ in all base projections. Such an element exists by correcting the $N$-multiple of an arbitrary lift in the divisible affine kernel. Its order-$N$ orbits can be cut into pieces of lengths $l_0\le l\le2l_0$, with $l_0=\lceil R^{42}\rceil=o(N)$. In each piece the projections are pairwise distinct in each factor.

We use integer interpolation with a few extra columns. Take \(c\ge1\) as in Lemma \ref{row}. Encode each row \(i\) in a piece by the \(a=\lceil\log l\rceil\) bits of \(i-1\). Let \(U\) be the evaluation matrix of all squarefree bit monomials of degrees \(0,\ldots,c-1\). Its entries are zero or one and its column count
\[
 t_l=\sum_{j=0}^{c-1}\binom{a}{j}=O_c((1+\log l)^{c-1})
\]
is \(o(R)\). For any subset \(S\) of at most \(c\) rows, each \(i\in S\) is isolated by a product of at most \(c-1\) literals. For each other row choose a differing bit and take that bit or its complement with value one on \(i\). Repeated literals can be dropped. Expanding the product uses only our columns with coefficients \(0,\pm1\). At each place take \(S\) to be the exceptional rows of Lemma \ref{row} for all shifts together. Place the coefficient vector for each \(i\in S\) in column \(i\) of \(V_v\), putting zero in the other columns. The selected rows of \(UV_v\) are exactly identity rows over \(\Z\), including when indices coincide modulo the residue characteristic. Use conjugate-compatible choices at infinity. Write \(D_i\) for the tuple of raw row blocks, and set
\[
 M_v=\max_i 2^{2L_v(D_i)},\quad
 B_2=\lceil 4l_0 H_2+\log(d_K\rd(K))+2\rceil .
\]
For each entry choose one $V'$ over $K$ approximating the respective $V_v$ with radii $M_v^{-1}$ at infinity and $|2^{B_2}|_v^{-1}M_v^{-1}$ at the finite places. This is possible by (\ref{cover}), since $\sum_v\omega_v\log M_v\le2l H_2\le4l_0 H_2$. All finite radii are in the value groups, and almost all conditions are integrality.

On the piece take $\Pi=(I_l-UV')\otimes I_{\rm jet}$, and then take the direct sum over pieces. A piece costs at most $t_l/l\le R^{-41}$ in relative rank for large levels, including the jet multiplicity. The direct sum has the same bound. For each step the $(i,j)$ block of $A_\lambda$ is
\[
 D_{i,\lambda}(\delta_{ij}-(UV_v)_{ij})
       + D_{i,\lambda}(U(V_v-V'))_{ij}.
\]
The first term vanishes on the selected rows. At every other row it is controlled by \(b_v\) and integer coefficients. For the second term the product of the row norm and \(M_v^{-1}\) is at most one in the entry maximum. Thus a common log bound at finite places for \(\Pi\) and all \(A_\lambda\) is
\[
 b_v+\log|2^{B_2}|_v^{-1}.
\]
For \(\Pi\) alone omit \(b_v\), since the centers are integral and \(M_v\ge1\). In particular \(\|\Pi\|_{v,\max}\le1\) for \(v\mid p\). At infinity the entries cost at most \(b_v+O(\log(2+t_l))\) bits. Operator norms add at most \(\log n=O(\log m)\) bits. The common weighted finite bound is at most \(H_2+B_2\), independently of the number of pieces and shifts. No interpolation factorial is needed.

At the original complex place let $D_{\rm good}$ be the polynomial jet on the good rows and zero elsewhere, and define the analogous character operator $J_{\rm good}$. With $J$ the full character operator, write
\[
 A_\lambda-J =
 \underbrace{A_\lambda-D_{\rm good}+J_{\rm good}-J}_{\text{small rank}}
 +\underbrace{D_{\rm good}-J_{\rm good}}_{\text{small norm}} .
\]
The difference $A_\lambda-D_{\rm good}$ has rank at most $\operatorname{rank}(\Pi-I)$ plus the number of omitted scalar rows, by inserting $\mathsf{D}_\lambda$ just for the rank count. Bound its norm using the complete $A_\lambda$ and $D_{\rm good}$, without bounding the unmodified bad rows. The second bracket has the required accuracy by Section \ref{sec:approx}. Choose the tubes to lose at most $R^{-40}$ of the rows. Section \ref{build} makes the station correction. No separate approximation of a rank factor is necessary on the grid.

At an embedding over $F$ the relation $A_\lambda=\mathsf{D}_\lambda\Pi$ persists. Relabeling the original algebraic grid by its Galois action transports the raw jet of the same polynomial, since the coefficients and tangent derivations are defined over $F$. The correction is still of small rank, and the analytic bounds outside the tubes apply with $C_0$. On the tubes take a zero reference, counting their dimension in rank. All resulting norm bounds on differences follow from the complete bounded operators and the good reference.
\end{proof}

\section{Obtaining conditioned subgroups}\label{sec:stop}
Let \(W_0=\Sym^k V_\Q\subset\mathcal L_\Q\), using invariant tensors. Its saturated lattice has the permutation-orbit sums as basis. Now \(h=(\tau C_0^{-1}e)^{\otimes k}\) has first entry \(\tau^k\).

\subsection{The residual translations}
Write \(L_\ell=F(E[\ell])\). We need the simultaneous Kummer image of the \(r\) primary points over \(L_\ell\) to be \(E[\ell]^r\) for sufficiently large \(\ell\). For each auxiliary projection choose the literal zero division point on the base. It contributes no Kummer translation.

\paragraph{CM.}
Away from the conductor and discriminant, \(E[\ell]\) is free of rank one over \(A_\ell=\mathcal O/\ell\), by the period lattice locally at \(\ell\). The Galois image over \(F\) is contained in \(A_\ell^\times\). In fact the CM open-image theorem gives equality for all sufficiently large $\ell$ over $F=K_{\rm cm}(i)$, which contains the endomorphism field \cite[Definition 3.2 and Theorem 3.3]{LT}. We give a weaker argument using one Frobenius. Choose a fixed rational prime $v>5$ of good reduction splitting completely in the finite Galois extension $F(E[3])/\Q$. For existence take the minimal polynomial of an integral primitive element. Infinitely many primes divide its nonzero integer values. Indeed after shifting the polynomial to have nonzero constant $c$, its value at $cMt$ divided by $c$ is integral and congruent to one modulo $M$. For a product $M$ of any prescribed primes, choose $t$ to make the absolute quotient greater than one. Outside the discriminant and index exceptions a root gives a degree-one prime, hence complete splitting by normality.

At a place over $v$ take arithmetic Frobenius $B$ on $E[\ell]$, $\ell\ne v$. Its characteristic polynomial is the reduction of $t^2-a_v t+v$, and $a_v\equiv 2\bmod 3$ since all of $E[3]$ is fixed. In particular $0<|a_v|\le2\sqrt v<v$ by Hasse's bound \cite[Theorem 8.3]{Has}. Exclude also divisors of $(a_v^2-4v)(1-a_v+v)$, a nonzero integer. Then $B$ is nonscalar, $1,B$ span $A_\ell$, and $B-1$ is invertible. The extra condition on $E[3]$ will let us use this same element for the auxiliary slots. It is independent of the receiving prime, even if $p=3$.

The \(R_i\) are independent over \(\mathcal O\) modulo torsion. Express coefficients in a basis \(1,\alpha\), subtract the conjugate relation and use that \(\alpha-\bar\alpha\) is an isogeny. Finite generation and saturation now give an injection \(A_\ell^r\to E(F)/\ell E(F)\) for all sufficiently large \(\ell\). The Kummer image is additive and stable by \(B\), hence an \(A_\ell\)-submodule. A proper image is annihilated by a nonzero row over \(A_\ell\), using a deficient component if split.

\paragraph{Non-CM.}
Serre's open image theorem over the fixed field \(F\), as stated in \cite[Theorem 3.1]{LT}, gives the full \({\rm GL}_2(\F_\ell)\) for all sufficiently large \(\ell\). Indeed the open adelic group contains the full factors away from a finite set. Here the coefficient injection is over \(\F_\ell\), by saturation of the rational points in \(E(F)\). The residual Kummer image is stable under the full matrix algebra, since elementary transvections give the off-diagonal matrix units by subtraction and products give the others. Applying these units shows it has the form \(\F_\ell^2\otimes U\) for a subspace \(U\subset\F_\ell^r\). A proper image is killed by a nonzero scalar row. Take \(B=2I\).

\paragraph{Common descent.}
For either deficient image, the Kummer cocycle of the indicated linear combination restricts to zero over \(L_\ell\). It descends to a cocycle \(c\) on \(\Gal(L_\ell/F)\). Since \(B\) is central there,
\[
 (B-1)c(g)=(g-1)c(B).
\]
It is a coboundary, contradicting the coefficient injection by the Kummer sequence. This proves the claimed image. In both cases $r=1$ uses a single coefficient. Only the diagonal commutator is then needed below.

For completeness we compute the bottom block of the action. Write \([a]_j\) for partial multiplication in argument \(j\) of \(\cB\). For \(T',U'\in E[\ell]\), choose \(x\in\cB(T',U')^\times\). The ratio
\[
 e_\ell(T',U')=[\ell]_2x/[\ell]_1x
\]
uses two scalars under rigidification. It is independent of scaling, bilinear by interchange of the two multiplications and alternating by symmetry and oddness of \(\ell\). For \(P'\) variable and \(U'\) fixed, the inverse ratio defines a nowhere-zero section of \([\ell]^*\cB_{U'}\). Translation by \(T'\) changes it by \(e_\ell(T',U')^{-1}\). If all these pairings are one, the section descends through the finite \'etale quotient and \(\cB_{U'}\) is trivial. Its class is \(U'\). This proves nondegeneracy.

For a class \(Q\) choose \(\ell Q'=Q\). The same ratio for \(x\in\cB(T',Q')^\times\) now takes values in \(\cB(T',Q)^\times\) since only the denominator is a scalar. To check the lift, write $A=[\ell]_1x$, $B=[\ell]_2x$. Then $[\ell]_1 B=[\ell]_2 A=A^\ell$ under the rigidification, so $B/A$ is killed by $\ell$. For two inputs in the first variable choose their partial product as the lift of the sum. Interchange makes $B$ multiplicative in these inputs and $A$ multiplicative as well. Thus the ratio is a group lift. Applying the same argument to a partial product in the second argument proves the variation formula. Changing \(Q'\) by \(U'\) multiplies the lift by \(e_\ell(T',U')\). Thus over the torsion field the image acts on the graded coordinates by
\[
 (x,v,z)\longmapsto(x,v+n_0xu,z+B_uv+xt),\qquad
 (B_uv)_{ij}=e_\ell(v_i,u_j)\quad(i\le j)
\]
in additive notation, where \(u\) runs through the Kummer vectors above. The commutator gives the central translation \(n_0(B_uv-B_vu)\). Inputs on one factor give the corresponding diagonal with multiplier \(\pm 2n_0\), inputs in distinct factors the off-diagonal with multiplier \(\pm n_0\). Thus all central translations occur for large \(\ell\), and the action is transitive on the primary and toric coordinates at \(x=1\) with the auxiliary slots fixed. The same individual residual images occur in \(\Gal(K_N/F)\) for \(\ell\mid N\) by restriction.

Explicitly, for \(i<j\), take \(u\) supported on \(j\) and \(v\) on \(i\) with pairing a generator. Only position \((i,j)\) occurs, because \((j,i)\) is absent. For a diagonal take both on \(i\). Thus no linear relation between central slots remains as \(r\) increases.
Here the fields and reductions can be tracked explicitly. Over $L_\ell$ the roots of unity are fixed by the Weil pairing. The top column has middle part $n_0u$ since the mark projects to $n_0R_i$, whereas the extension classes in the middle columns use $R_j$ themselves. Choosing other lifts only changes the unknown bottom entry of the top column. The central commutator cancels it. For $\ell\mid N$ the map from grid labels at level $N$ to level $\ell$ multiplies the group point by $N/\ell$ and reduces the numerator with its carry. On the uniformizing lattice this is reduction of coordinates, and it is surjective and equivariant. The resulting fields of definition are nested. Restriction from the finite Galois extension $K_N/F$ therefore gives the full individual residual action. Explicitly if $a=\ell c+a_0$ with $0\le a_0<\ell$, the group point at level $\ell$ is $[N/\ell]Y'-[c]\mathcal P_0$. Its $\ell$-multiple is $[a_0]\mathcal P_0$. The argument below makes no joint surjectivity assumption.

\paragraph{Explicit spanning determinant for the simultaneous action.}
We make the open orbit argument of \cite[Lemma 10.1]{FW} quantitative at the level of one integral minor. The projection to the marked coordinate and the auxiliary slots induces
\[
 \pi: W_0\longrightarrow \Sym^k(\Q\oplus A),\qquad
 \pi(h)=(\tau,U)^{\otimes k}.
\]
Without CM identify $A$ with the four entries of the two-column matrix $U=\mathcal U$. A \emph{single} matrix $g$ acts by $U\mapsto gU$ on both columns. With CM take $A=\Q^2$ and $U=U_1$. Put $s=\dim A$, $t=\binom{s+k}{s}$ and $m_k=\binom{s+k}{s+1}$. These symbols are local to the argument.

Use the $t$ multi-indices $\gamma\in\Z_{\ge0}^s$, $|\gamma|\le k$. Define fixed integral matrices
\[
 g_\gamma=
 \begin{cases}
  (k+1)I+\operatorname{mat}(\gamma)&\text{without CM},\\
  (1+\gamma_1)I+\gamma_2D_\alpha&\text{with CM}.
 \end{cases}
\]
Use row order for the four matrix entries. In the first case strict diagonal dominance gives invertibility. In the second case the corresponding CM element is nonzero. The linear part of $\gamma\mapsto g_\gamma U$ is the map $R_U$ given respectively by $M\mapsto MU$ and $(a,b)\mapsto aU+bD_\alpha U$. Thus
\[
 \det R_U=\begin{cases}
    (\det U)^2=\tau^2&\text{without CM},\\
    \det[U\ D_\alpha U]=\tau\det L&\text{with CM}.
 \end{cases}
\]

In the orbit-sum basis define the integral homogeneous polynomial on the tensor space
\[
 \mathcal D(z)=\det\big[(1\oplus g_\gamma)^{\otimes k}\pi(z)\big]_\gamma ,
\]
where the vectors indexed by $\gamma$ are columns. At the distinguished tensor,
\begin{equation}\label{orbitdet}
 \mathcal D(h)=\pm(\tau\det R_U)^{m_k}
      \prod_{|\gamma|\le k}\gamma!,\qquad
 \gamma!=\prod_{i=1}^s\gamma_i!.
\end{equation}
Indeed the entries are $\tau^{k-|\beta|}(g_\gamma U)^\beta$ as $\beta$ ranges over the same simplex. The exponent of $\tau$ is $\sum_\beta(k-|\beta|)=m_k$. Translation of the variables acts triangularly with diagonal one on polynomials of degree at most $k$. The linear substitution contributes $(\det R_U)^{m_k}$ by summing the exponents of one coordinate over the monomials, first on diagonal matrices and then by density of diagonalizable matrices. Finally replace each ordinary monomial by the product of monic falling factorials. Evaluation on the simplex gives a triangular matrix with diagonal $\gamma!$. This proves (\ref{orbitdet}) over $\C$ without a separate-image assumption.

\paragraph{The integer witness and exceptional primes.}
Fix a proper rational subspace $W\subset W_0$ sufficiently close to containing $h$. The threshold for closeness can be chosen independently of $W$, since $\mathcal D(h)\ne0$ and $\mathcal D$ is fixed. For a saturated basis $b_i$ of size $B(W)$ the polynomial $\mathcal D(\sum_i c_i b_i)$ is nonzero, as seen by taking a complex linear combination close to $h$. It has degree at most $t$ in each variable. Some $c_i\in\{0,\ldots,t\}$ therefore give an integral $z_W\in W$ with
\[
 1\le|\mathcal D(z_W)|\ll_{E,r,k}(1+B(W))^t .
\]
The choice is simultaneous for all primes. Exclude prime divisors of this integer and of the finitely many nonzero $\det g_\gamma$, together with the fixed finite exceptions for the residual images. This costs $O_{E,r,k}(1+\log B(W))$ primes. It is this witness that reduces modulo $\ell$. No complex period is reduced.

Without CM all the prescribed $g_\gamma\bmod\ell$ belong to the auxiliary image by Serre's theorem. Their lifts to the full representation need not have prescribed primary entries, since the projection forgets those entries. A cyclotomic unit factor in (\ref{relabel}) multiplies a whole tensor by a nonzero scalar and does not change its span.

\paragraph{One Frobenius suffices in CM.}
Here the matrices $g_\gamma$ need only serve as tests. Let $\pi_1,\pi_2$ be the two algebraic roots of $t^2-a_vt+v$ for the fixed prime above. They generate distinct prime ideals of norm $v$ in the ring of integers of their imaginary quadratic field. Indeed their norms equal $v$, and if the ideals coincided they would contain $a_v=\pi_1+\pi_2$, forcing $v\mid a_v$. Hence the numbers
\[
    \pi_1^a\pi_2^j,\qquad a,j\ge0,\quad a+j\le k
\]
are pairwise distinct by taking valuations at the two ideals. Denote the discriminant of the monic polynomial with these roots by $\mathfrak d_k$. It is a fixed nonzero integer by symmetry. Exclude its prime divisors. The extra cost is independent of $W$ and the level, since $k$ is fixed first.

Over $\overline{\F}_\ell$ diagonalize $B$. Its eigenvalues are the reductions of $\pi_1,\pi_2$ in some order. Each test matrix $(1+\gamma_1)I+\gamma_2D_\alpha$ is diagonal in that basis because it commutes with $B$ and the spectrum is simple. Thus in the induced monomial coordinates on the projection, no test matrix can supply a missing coordinate of $\pi(z_W)$. Since the test determinant is nonzero, all $t$ coordinates of this vector are nonzero. The columns
\[
   \big((1\oplus B)^{\otimes k}\big)^n\pi(z_W),\qquad 0\le n<t,
\]
form a diagonal scaling of the Vandermonde matrix on the displayed weights, and so span over $\F_\ell$ as well. These are actual projected Galois translates. Neither surjectivity onto the full Cartan nor independent images on the different copies are needed. Trace zero would invalidate this shortcut, since the two squares would then agree.

\paragraph{Multiplicity check.}
One can also see explicitly why the repeated copies do not cause a deficiency. Without CM, for $a,j\ge0$, $a+2j\le k$, put $c=k-a-2j$. In the dual polynomial space use all entries of
\[
 X^c(\det Y)^j\operatorname{Sym}^a(Y)
\]
where $Y$ is a two-column matrix and the symmetric power here is the ordinary matrix on binary forms, with the action on columns. Choose the convention $\operatorname{Sym}^a(gY)=\operatorname{Sym}^a(g)\operatorname{Sym}^a(Y)$. The $a+1$ columns give the repeated copies, up to duality. To check the basis claim at a fixed degree $n$ in $Y$, restrict the entries of $\operatorname{Sym}^n(Y)$ to $Y=u v^\tr$. They give all $(n+1)^2$ distinct products of degree-$n$ binary monomials in $u$ and $v$ times nonzero binomial factors. The other terms vanish on this locus. Divide any remaining relation by $\det Y$ and induct on $n$. The dimension identity $\binom{n+3}{3}-\binom{n+1}{3}=(n+1)^2$ finishes the check, also over an algebraic closure in characteristic $\ell>k+1$.

Pairing each entry with $\pi(z)$ defines a square matrix $E_{a,j}(z)$ of size $a+1$. Its complex value satisfies
\[
 \det E_{a,j}(h)
 =\tau^{c(a+1)}(\det U)^{j(a+1)+a(a+1)/2}\ne0 .
\]
In fact there is an integral identity for \emph{all} tensors $z$, including the generally non-pure witness. Without CM it is
\begin{equation}\label{blockdet}
 \mathcal D(z)=
 \pm\left(\prod_{|\gamma|\le k}\gamma!\right)
 \prod_{a+2j\le k} \det E_{a,j}(z)^{a+1}.
\end{equation}
To prove it, use the preceding basis of matrix entries over $\Q$ in the rows of the orbit matrix. For the reference projected tensor $z_0=(1,I)^{\otimes k}$ each $E_{a,j}(z_0)=I_{a+1}$. In a column indexed by $g=g_\gamma$ the block for $z$ is the matrix
\[
 (\det g)^j\operatorname{Sym}^a(g)\,E_{a,j}(z).
\]
Thus each block for $z_0$ undergoes right multiplication by $E_{a,j}(z)$, a map on square matrices with determinant $\det E_{a,j}(z)^{a+1}$. The row basis change cancels from the ratio with the reference determinant. Formula (\ref{orbitdet}) at marked coordinate one and auxiliary matrix $I$ gives the remaining constant. The equality is polynomial with integral coefficients, so persists on reduction. In particular every block at $z_W$ has full rank at every surviving prime. The multiplicity $a+1$ appears explicitly in (\ref{blockdet}). This proof requires no semisimplicity assertion about the residual representation.

In CM the analogous complex coordinates at $h$ are $\tau^{k-a-j}U_+^a U_-^j$, where $U_\pm$ are the two eigen-coordinates. All are nonzero for $a+j\le k$. The integer witness and the Frobenius argument apply to split and inert auxiliary primes alike.

If $W_\ell$ were stable at a surviving sufficiently large prime, its projection would therefore be full. Yet its nonzero annihilator has a nonzero fixed form under the normal unipotent $\ell$-group over $F(E[\ell])$ by orbit counting. The primary Kummer and central translations above are unchanged, since a pure zero mark has zero translation. They act transitively on the primary and toric entries at marked coordinate one for every fixed pure tuple. For $\ell>k+1$, interpolation and homogeneity make that fixed form a polynomial in the marked and pure coordinates alone. In detail, the annihilator here is taken inside $((W_0)_{\F_\ell})^\vee$. Its order is a positive power of $\ell$, and the number of fixed vectors is congruent to that order modulo $\ell$. Since zero is fixed there is another fixed vector. The orbit-sum basis identifies its evaluation on pure powers with an ordinary homogeneous polynomial. On setting the marked coordinate equal to one, subtract its value with all primary and central coordinates zero. The difference vanishes on the full affine grid and has degree less than $\ell$ in each variable. Repeated one-variable interpolation makes the difference identically zero. Rehomogenizing shows that the functional factors through $\pi$. This contradicts full projection. Thus the moved-subspace estimate required below persists, with no reduction of transcendental periods modulo $\ell$. The stopping and separation arguments use the same nonzero marked coordinate $\tau$. All scales are set anew for this $d,k$.
\subsection{Stopping, conditioning and the index test}
\begin{prop}\label{condition}
There are unbounded levels \(m\) prime to \(p\) and scales satisfying (\ref{orders}) for which (\ref{columns}) is conditioned at \(C_0\). For every automorphic image \(\mathfrak S'\) of the chosen subgroup and every rational space \(W'\) of dimension \(1\le w'<s_*\), \(d_{W'}(\mathfrak S')\ge D\).
\end{prop}
\begin{proof}
Following \cite[\S6.3]{FW}, start with a large target \(M_*\), and put
\[
 \delta_*=a_*/100,\quad \epsilon_*=(\delta_*/4)^b/200,\quad
 M_j=M_*^{100^{-j}},\qquad y_j=(\log M_*)^{\epsilon_*(4/\delta_*)^j}.
\]
Intersect \(W_0\) with the kernels of all integral rows of sup norm \(\le2^{y_j^2}\) taking absolute value \(<2^{-M_j^{1/10}}\) on \(h\), calling the result \(W_{j+1}\). These spaces decrease. Solving an independent subsystem on a nonzero minor for \(j\ge1\) gives
\[
 \dist(h,(W_j)_\C)\le2^{O_b(y_{j-1}^2)-M_{j-1}^{1/10}}\le2^{-M_j^5}.
\]
Clearing minors gives spanning columns of size \(2^{O_b(y_{j-1}^2)}\). Project onto a nonsingular minor of these columns. The projected saturated lattice contains the lattice of this minor, so its index is at most the absolute determinant. A Hermite basis has entries bounded by this index. Lifting by the inverse minor costs at most a further fixed power of the column bound. Hence \(B(W_j)\le2^{y_j^{\delta_*}}\) since \(y_j^{\delta_*}=y_{j-1}^4\). At \(j=0\) the distance is zero and \(B(W_0)=1\). All spaces are nonzero. Take the first equality \(W_j=W_{j+1}\), with \(j<b\). Write \(W=W_j\), \(w=\dim W\), \(y=y_j\), and take
\[
 \Lambda=\prod_{y\le\ell\le2y,\ \ell\ {\rm prime}}\ell,\quad
 t_0=\lceil y^{a_*/4}\rceil,\qquad D=y^{t_0},\qquad
 m=q_0\Lambda^w\in[M_j,2M_j]
\]
with \(q_0\) prime. Then \(\log\Lambda\asymp y\), \(\log R=o(\log D)\), \(\log D=o(\log m)\), and \(\log B(W)=o(\log D)\), uniformly over the finitely many possible \(j\). All prime factors of \(m\) tend to infinity.
Indeed $j<b$ is bounded, $y=(\log M_*)^\alpha$ with $0<\alpha\le1/200$, and $M_j$ is a fixed positive power of $M_*$. Consequently $\Lambda^b=M_j^{o(1)}$ and $\log D\asymp y^{a_*/4}\log y$ dominates both $y^{\delta_*}$ and $(\log\log M_*)^2$. All comparisons are eventually valid uniformly in the finitely many choices of $j$.

At each \(\ell\mid\Lambda\) choose a complement \(C_\ell\) to \(W_\ell\). Impose membership in these complements modulo the respective primes, and impose zero first coordinate modulo \(q_0\). This defines \(\mathfrak S\) of index \(m\) by the Chinese remainder theorem. We choose \(q_0\) before choosing the complements. Fourier inversion on \(\mathfrak S\) yields Vandermonde blocks of size \(m\), one per character restriction. In a block the frequency differences have form
\[
 f-f'=\frac N\Lambda\big((s/q_0)e^*+f_0\big),\qquad
 |s|<q_0\Lambda,\quad (f_0)_1=0,\quad\norm{f_0}_\infty<\Lambda
\]
with \(e^*\) the first coordinate and \(f_0\) integral. This follows by testing on \(\Lambda\) times each coordinate vector other than the first and on \(q_0\Lambda\) times the first. For each \(f_0\) at most one prime can give a nonintegral \(s/q_0\) within \(2^{-M_j^{1/5}}\) of \(-f_0(h)/\tau^k\), by separation of distinct reduced fractions. There are \(M_j^{o(1)}\) rows and \(M_j^{1-o(1)}\) eligible primes by the prime number theorem. For integral \(s/q_0\) this closeness forces the row in parentheses to vanish on \(W\) by the stopping equality. The row also kills \(C_\ell\) modulo every \(\ell\mid\Lambda\) since its evaluation divided by \(\Lambda\) is integral on the lifts of \(\mathfrak S\). Thus it is divisible by \(\Lambda\), impossible for a nonzero row of this size.
More precisely, the annihilator of $\mathfrak S$ in the dual module has size $m$, so every restriction character has $m$ extensions, represented once in the frequency cube. Possible nonintegral fractions from different candidate primes are separated by at least $(2M_j)^{-2}$. The number of forbidden primes is bounded by $(2\Lambda+1)^{b-1}$, versus $\gg M_j/(\Lambda^w\log M_j)$ candidates. For an integral first coordinate the tested row has size $<\Lambda<2^{y^2}$ and its evaluation on $h$ is smaller than $|\tau|^k2^{-M_j^{1/5}}<2^{-M_j^{1/10}}$. It therefore kills the saturated lattice of $W$. Its vanishing on $C_\ell$ follows for every choice of complements by the Chinese remainder theorem. The prime choice is consequently uniform in all subsequent random choices.

For fixed \(f,f_0\), successive values of \(s\) give node spacing \(|\tau|^kN/(q_0\Lambda)\). Only \(m^{o(1)}\) neighbors can be within \(m^{-3}\) of a node. Summing positive log inverse distances gives \(O(m\log m)+m^{1/5+o(1)}\). The nodes have polynomial size, so Lagrange numerator sizes, row factorials and Fourier normalization give conditioning.
In detail, for $t_f=f(h)$ the row of the ordinary inverse Vandermonde at $f$ has coefficient sum bounded by
\[
 \frac{\prod_{f'\ne f}(1+|t_{f'}|)}
      {\prod_{f'\ne f}|t_f-t_{f'}|},
\]
where only extensions in the same block occur. Each close neighbor contributes at most $O(M_j^{1/5})$ bits by the preceding exclusion, and the rest at most $3\log m$ each. The numerator and the conversion from powers to divided powers each cost $O(m\log m)$ bits. The finite character matrix is unitary after scaling by $|\mathfrak S|^{-1/2}$. Its scaling costs $O_b(\log m)$ bits. This proves the two operator bounds without a smallest-gap estimate raised to the $m$-th power.

Suppose \(W\subsetneq W_0\) for unbounded targets. At all but \(O(1+y^{\delta_*})\) interval primes at least half the Galois group moves \(W_\ell\), by the residual argument. A positive fraction of automorphisms therefore move at least a quarter of the interval primes. No independence of the residual fields is needed. For one such action \(g\) on the tensor lattice, choose the complements independently and uniformly. At a moved prime put \(I=W_\ell\cap gW_\ell\). A nonzero intersection of $g C_\ell$ and $W_\ell$ forces $\ell\mid d_W(g\mathfrak S)$ by reduction modulo $\ell$.

To see the averaging explicitly, write $s$ for the number of interval primes. Each moved reduction has a proper stabilizer, so the expected fraction moved is at least $(1-o(1))/2$. As the fraction is at most one, a fixed positive proportion of automorphisms move at least $s/4$ of them. For such a fixed $g$ put $B=gW_\ell$ and choose a splitting of the ambient space as $B\oplus J$. Write $gC_\ell$ as the graph of a uniform map $A:J\to B$. The induced map $W_\ell/I\to B/I$ is the fixed projection minus $A$ on an injectively projected copy of $W_\ell/I$ followed by reduction modulo $I$. It is uniform because maps on a subspace extend. If $r=w-\dim I>0$, its singular probability is $1-\prod_{j=1}^r(1-\ell^{-j})\ge1/\ell$. Only the complements are sampled independently. For a nonzero kernel class choose a representative in $W_\ell$. Its projection lies in $I$. Subtract that projection to get a nonzero element of $gC_\ell\cap W_\ell$. Conversely any nonzero element of this intersection projects to zero and lies outside $I$. The sum $W_\ell+gC_\ell$ is then proper since the two dimensions sum to $b$.

Partition the moved primes into \(t_0\) comparable groups, each with \(\gg y/(t_0\log y)\) primes. The probability of at least one success per group is at least
\[
 (1-e^{-c/(t_0\log y)})^{t_0}\ge(c'/(t_0\log y))^{t_0}\ge D^{-a_*/2}
\]
eventually, giving total index at least \(D\).
For the probability estimate, $t_0\log(t_0\log y/c')=(a_*/4+o(1))\log D$. Conditional independence for fixed $g$ gives the product in the display. Interchanging the finite averages in $g$ and the complements gives a single choice for that level, with a successful fraction $\gg D^{-a_*/2}$. Since $i\in F$, each embedding extending the chosen embedding of $F$ represents exactly one complex place and has place weight $2/[K_N:\Q]$. For the identity the sums $C_\ell+W_\ell$ are full at every interval prime and the first coordinate of some lattice basis vector survives at $q_0$ since $B(W)< q_0$. Hence $d_W(\mathfrak S)=1$ by the Chinese remainder theorem. The distinguished embedding cannot be successful. The weight loss from restricting to this base embedding is the fixed factor $2/[F:\Q]$. This supplies the required weight before any chain is built.

Build the chain of Section \ref{build} for this conditioned subgroup. At the selected embeddings the jets in Section \ref{sec:shifts} relabel by Galois action over \(F\), using the original \(C_0\). Equation (\ref{relabel}) gives the required image subgroup. The bounds just proved give (\ref{criterion}) for this \(W\) since \(m\le2M_j\). Proposition \ref{compressed} now contradicts case 1 of Proposition \ref{trace}. Indeed the original embedding still has relative error $\le2^{-U^{50}}$ by Section \ref{build}. At the conjugate embeddings the original height and norm scale $mR^{O(1)}$ fits inside $PR^{O(1)}$, and taking any fixed positive accuracy exponent in Proposition \ref{compressed} gives at least the required $P$ bits. Thus the first equality occurs at \(j=0\) eventually. In that case the chosen subgroup has codimension \(s_*\) modulo each \(\ell\mid\Lambda\), unchanged by any automorphism. A space of dimension \(w'<s_*\) leaves codimension at least one. Therefore \(\Lambda\mid d_{W'}(\mathfrak S')\), and \(\Lambda\ge D\) eventually.
\end{proof}


\section{Polynomial samples at the receiving prime}\label{sec:finite}
For the mixed argument we now connect the labeling of Lemma~\ref{locallabel} to the increments (\ref{increment}) and the varying full tensor (\ref{correct}). Use the free parameters $\Gamma_{\rm free}=a=(q,t,g)$ of Section~\ref{sec:hyper}. When a grid numerator is also needed, $x$ denotes its ratio to $N$.

\subsection{A single scaling variable before the jet}
Fix a polynomial expression $f$ for an initial shift of Section~\ref{sec:approx}, with degree and coefficient bound $D_f=mR^{O(1)}$. Use free parameters $a=(q,t,g)$ and auxiliary symbols $\chi_j$. The values $s_j=s(R_j)$ are fixed rational numbers. Use $x,V_i,Z_{ij}$ as chart variables, where $V_i$ is on the affine vector extension and $Z_{ij}$ is invertible. Introduce one formal scalar $\lambda$. In the generators of $f$ use
\begin{align}
 W_i&=V_i+\exp_{E^\natural}(\lambda n_0 x\ell_i),\notag\\
 Y_{ij}&=Z_{ij}\exp(\lambda n_0 xg_{ij})H_{W_i}(\lambda s_j),\label{samplea}\\
 (X(W_i)-X(R_j))^{-1}
 &\ \rightsquigarrow\
 -\frac{(\lambda s_j)^2}{u(\lambda s_j)-(\lambda s_j)^2 X(W_i)} .\notag
\end{align}
Use the reciprocal expression for $Y_{ij}^{-1}$ and leave $W_\circ=V_\circ$ in every pure slot. The last line specifies a replacement of the generator. It agrees with the original inverse at $\lambda=1$. We apply these rules to a fixed polynomial representative, so they need not preserve all its relations at other values of $\lambda$. The second argument of the section varies in the \emph{algebraic parameter} $s$, independently of the formal log coordinate $q_j$ in the other variables.

Truncate the entire resulting function to degrees $<A_0'=\lceil 40P\rceil$ in $\lambda$, sum the retained coefficients at $\lambda=1$, and denote the result by $\Phi$. Only afterwards take the jet
\begin{equation}\label{sampleb}
 \left[\Phi\left(x+\xi_0,
     (T_i+\exp_{E^\natural} w_i)_i,
     (\rho_{ij}\exp v_{ij})_{i\le j}\right)\right]_{\deg_\xi<J}
\end{equation}
with $w_i,v_{ij}$ from (\ref{increment}), including $w_\circ=\xi_\circ$. Set $\chi_j=t_j+1/s_j$. There is no scaling or further truncation of the small parameters in these increments. In particular $\chi_j$ is never required to lie on a small disc.

\begin{lemma}\label{both}
At a fixed receiving place the retained blocks (\ref{sampleb}) give polynomial multiplication matrices over $K_N$ in $d_{\rm pt}-1$ variables with degrees $PR^{O(1)}$. They have joint size $PR^{O(1)}$ at polynomially bounded integer nodes. At the true tuple their entrywise error from the actual local jets is $\le 2^{-31P}$ eventually. At each complex embedding the retained samples are exact jets of one function per shift on the relabeled grid with common increment (\ref{increment}). They meet the localization hypotheses of Proposition~\ref{compressed}, allowing the omitted rows as additional rank.
\end{lemma}
\begin{proof}
We separate the local comparison from all estimates of global size.

\paragraph{An exact identity before truncation.}
At $a_p$ the value $z(s_j)$ is $q_j$. In the untruncated function at $\lambda=1$ the terms in $n_0\ell_i\xi_0$ and $n_0g_{ij}\xi_0$ cancel after (\ref{sampleb}). One obtains
\[
 \begin{aligned}
 W_i&=T_i+\exp_{E^\natural}\big(n_0x\ell_i+\xi_i\big),\\
 Y_{ij}&=\rho_{ij}\exp(n_0xg_{ij}+\xi_{ij}-\chi_j\xi_{zi}+q_j\xi_{ti})
                  H_{W_i}(s_j).
 \end{aligned}
\]
For a pure slot the argument is $T_\circ+\exp_{E^\natural}\xi_\circ$. The constant terms agree with Lemma~\ref{locallabel}. At fixed $s_j$ logarithmic differentiation in the first variable gives
\[
 d\log H_U(s_j)=(m(P,R_j)+\zeta(q_j))\,dz-q_j\,dt .
\]
This follows by the zeta identity in the complex chart and then as a series in $s_j$ by (\ref{HT}). The apparent poles of $m(P,Q)$ and $\zeta(q)$ at $s=0$ cancel. Since $\chi_j=\zeta(q_j)$ at the true tuple, the differential $d\log Y_{ij}-m(P,R_j)\,dz_i$ pulls back to $d\xi_{ij}$. The other invariant differentials pull back to the corresponding coordinate differentials as well. Thus these are precisely the true jets in the algebraic frame of Section~\ref{sec:labels}, to every order. Equivalently, equality follows by iteration of the commuting invariant derivatives starting at the common constant term.

\paragraph{Uniform error estimate.}
Use $v_p(p)=1$. Fix
\[
 b_{\rm jet}=2+\max_j v_p(s_j).
\]
On $|\xi|_p\le p^{-b_{\rm jet}}$ the arguments $w_i,v_{ij}$ at $a_p$ have valuation at least two, including $\chi_j\xi_{zi}$ since $v_p(\chi_j)\ge-v_p(s_j)$. Thus every $V_i$ stays in the integral affine chart, each $Z_{ij}$ and its reciprocal has norm one, and $|x+\xi_0|_p\le1$. These statements hold in Gauss norm, uniformly over labels with nonzero torsion projections.

Keep this substitution fixed while allowing $|\lambda|_p\le p$. All the scaled arguments $\lambda s_j$, $\lambda n_0(x+\xi_0)\ell_i$ and $\lambda n_0(x+\xi_0)g_{ij}$ have valuation at least one. Lemma~\ref{flow}, the translation estimate following it, and the scalar exponential show that every generator on this closed product domain has Gauss norm at most one. The moving inverse uses the unit $u(\lambda s_j)-(\lambda s_j)^2X(W_i)$, whose difference from one has norm less than one. The rounded coefficients of $f$ lie in $\Z[i,1/2]$. Since $p$ is odd, their dyadic denominators are units, and the full polynomial has Gauss norm at most one. These are estimates for the complete function, uniform in the order of torsion and in the completion.

The increment substitution does not involve $\lambda$, so coefficient extraction in $\lambda$ commutes with it on this domain. The tail at $\lambda=1$ has Gauss norm in the jet variables at most $p^{-A_0'}$. Reading any monomial of degree $<J$ therefore costs at most $p^{b_{\rm jet}(J-1)}$. In particular the entrywise error in the multiplication matrices satisfies
\begin{equation}\label{tailestimate}
 p^{-A_0'+b_{\rm jet}(J-1)}\le 2^{-31P}
\end{equation}
eventually, since $J=o(P)$, the mark is fixed and $p\ge3$. There is no sum over all torsion labels in this bound. It uses the jet in the unscaled increment. Scaling that increment together with the function would not give the complex comparison below.

\paragraph{Degrees and a joint denominator.}
The construction admits a direct differential calculation with two successive flows. First form the polynomial in the enlarged chart of Lemma~\ref{flow} by representing $Y$ by $Z H$, its inverse by $Z^{-1}H^{-1}$ and each inverse generator by $-s^2a_P^{-1}$. Use a separate moving argument for each slot, with speeds $s_j$. Hold the first chart variables fixed at this stage. The coefficient of $\lambda^l$ is the $l$-th iterate of the sum of the scaled moving derivations, evaluated at their initial values and divided by $l!$. After this evaluation the only remaining chart variables are $x,X,y,b,Z^{\pm1}$ in their respective slots. Next apply the translation and scalar flow with derivation
\[
 n_0x\left(\sum_i(q_i\partial_{zi}+t_i\partial_{ti})
         +\sum_{i\le j}g_{ij}Z_{ij}\partial_{Z_{ij}}\right).
\]
Its time is also $\lambda$. This order of pullbacks substitutes $W_i$ into every coefficient of the section, including its denominators. The two derivations need not commute. In order $h$ the denominators include $l!(h-l)!\mid h!$ from the two exponentials.

After setting $\lambda=1$ in the truncation, the jet is a third flow with constant formal increments. Its derivation is
\[
 \xi_0\partial_x+
 \sum_i(w_{zi}\partial_{zi}+w_{ti}\partial_{ti})
 +\sum_{i\le j}v_{ij}Z_{ij}\partial_{Z_{ij}},
\]
where the middle sum includes the pure slots. The coefficients $w_i,v_{ij}$ depend on the parameters and $\xi$, not on the chart variables. Its degree-$j$ term costs $j!$. Each differentiation in all three calculations raises degree by at most a fixed constant in the enlarged lists and increases coefficient sums by at most a constant times one plus the current degree. Laurent powers can be counted using both $Z$ and $Z^{-1}$. Evaluation at initial values and summing retained terms preserve these estimates with an additional polynomial factor in the number of orders.

Thus for $B_0'=1+D_f+A_0'+J$ one common denominator before torsion evaluation is
\[
 D_{\rm in}\ C^{O(B_0')}\,(A_0'-1)!\,(J-1)!,
\]
where $D_{\rm in}$ is the common input denominator and $C$ now also clears all fixed rational substitutions, including $1/s_j$. Degrees are $O(B_0')$ and log coefficient sums are $O(B_0'\log(2+B_0'))$. The initial coefficient count is polynomial in $D_f+1$ since the generator list is fixed. The bound charges total differentiation order once for the entire polynomial. Multiplying a separate factorial cutoff for every occurrence of a generator would be too expensive.

Evaluation at $x$ with denominator $N$, at the torsion coordinates of (\ref{chord}), and at roots of unity adds a common denominator dividing $(C_4N^3)^{O(B_0')}$ for a fixed integer $C_4$. At infinity these values and the integer nodes are polynomially bounded. This proves the joint size and degree assertions since $B_0'\log m=PR^{O(1)}$. All retained values lie in $K_N$. The choice of local splitting need only select actual torsion points and roots of unity in the fixed algebraic grid. No infinite series is evaluated at an integer interpolation node.

\emph{Complex comparison.}
At each embedding label the torsion by \(\Omega\theta_i\) and roots of unity by \(\exp(\tau\theta_{ij})\). The relabeling is linear by Section \ref{sec:labels}. The function evaluated on these labels is the conjugate of \(\Phi\), with arguments \(x,(\Omega\theta_i),(\exp(\tau\theta_{ij}))\). By (\ref{sampleb}) the increment is exactly (\ref{increment}). Here $\Phi$ need not match across the two faces in the marked coordinate. All faces are discarded before periodization in Section~\ref{compress}. Both matrix norms are polynomial in \(m\) by triangularity. The inverse generators were already expanded before taking the jet, so the only elliptic poles are above zero. Away from tubes of radius \(R^{-B_1}\), the first period row is a real isomorphism to \(\C\), giving holomorphic neighborhoods of comparable smaller width. The generator growth is polynomial in \(R\), and degree and coefficient estimates give log bound \(PR^{O(1)}\). The enlarged tubes cost \(O((R^{-B_1}+N^{-1})^2)\) per elliptic projection, and cube boundaries \(O(R^{-B_1}+N^{-1})\). Choose \(B_1\) large. Scattered omitted rows after relabeling can be compared to the full meromorphic jet outside those tubes at additional normalized rank at most \(s_E/N^2\). 
In particular we first fix the local labeling at the place $v$ and regard its torsion points and roots as elements defined over $K_N$. The embedding transports these algebraic entries. We never apply a complex embedding to a $p$-adic power series at its true transcendental parameters. The source of the complex jet is the finite polynomial after function truncation. Translating the torsion argument by $w_i$ adds $\Omega^{-1}w_i$ to its label and multiplying the root by $\exp v_{ij}$ adds $v_{ij}/\tau$ to the toric label. This explains why the increment is independent of the individual row and shift.
\end{proof}

\subsection{Reusing the corrected rows at every sample}
At a receiving place $v$ let $M_v$ now denote the diagonal zero-one projection onto the rows where every torsion projection is nonzero, including every jet coefficient of each such row. It is a rational matrix in the \emph{original} register basis. Its indices can depend on $v$. Let $J_{v,\lambda}(\Gamma_{\rm free})$ be the polynomial block diagonal from Lemma \ref{both} with omitted rows zero, in that same basis. The unmodified original diagonal is $\mathsf{D}_\lambda$. The retained rows are off every exact pole since the marks reduce to zero and the torsion projections do not. Thus
\begin{equation}\label{localerror}
 \|J_{v,\lambda}(\Gamma_{{\rm free},p})-M_v\mathsf{D}_\lambda\|_{v,\max}
 \le 2^{-31P}.
\end{equation}
Here and below $\|\cdot\|_{v,\max}$ denotes the maximum of the entry absolute values.

\begin{lemma}[Polynomial replacement]\label{replace}
Use the common $\Pi$ and the corrected shifts $A_\lambda$ of Lemma \ref{right}. The polynomial family
\begin{equation}\label{rightsample}
 \boxed{A_{v,\lambda}(\Gamma_{\rm free})
    =J_{v,\lambda}(\Gamma_{\rm free})\Pi+(I-M_v)A_\lambda}
\end{equation}
has degrees and joint size at the stated integer nodes bounded by $PR^{O(1)}$. Its error from $A_\lambda$ at the true tuple is at most $2^{-31P}$ at $v$. At every complex embedding its departure from the polynomial jet of Lemma \ref{both}, extended by zero on omitted rows, has normalized rank $O(R^{-40})$.
\end{lemma}
\begin{proof}
The identities behind the two assertions use different decompositions.
\begin{align*}
 A_{v,\lambda}(\Gamma_{{\rm free},p})-A_\lambda
   &=\big(J_{v,\lambda}(\Gamma_{{\rm free},p})-M_v\mathsf{D}_\lambda\big)\Pi,\\
 A_{v,\lambda}(\Gamma_{\rm free})-J_{v,\lambda}(\Gamma_{\rm free})
   &=J_{v,\lambda}(\Gamma_{\rm free})(\Pi-I)+(I-M_v)A_\lambda .
\end{align*}
The first identity and the ultrametric inequality give
\[
 \| A_{v,\lambda}(\Gamma_{{\rm free},p})-A_\lambda\|_{v,\max}
 \le 2^{-31P}\max(1,\|\Pi\|_{v,\max})
  \le 2^{-31P}.
\] In the second identity, the rank divided by the register dimension is at most $R^{-41}+s_E/N^2$. Relabeling is a permutation of the entire register. Neither matrix identity requires $\Pi$ to commute with $M_v$ or with a relabeling. The left multiplication by $I-M_v$ copies the omitted output rows. More explicitly, if $\Pi-I=UV$ and $I-M_v=WZ$, the difference factors as
\[
   \begin{pmatrix}J_{v,\lambda}U&W\end{pmatrix}
   \begin{pmatrix} V\\ Z A_\lambda\end{pmatrix}.
\]
This identity works also when neither factor commutes with the labeling permutation.

In the product description the auxiliary zero-torsion mask further simplifies. If \(T_\circ=0\), the auxiliary projection is a pole of \(X_\circ\) at every place. The entire output block of \(\mathsf D_\lambda\) was set to zero, hence the same block of \(A_\lambda\) is zero even if \(\Pi\) mixes the labels. It is also zero in \(J_{v,\lambda}\). Consequently \((I-M_v)A_\lambda\) is supported on at most the \(r/N^2\) fraction coming from primary omissions. This observation is unnecessary for the bound, but ensures that no hidden output term depends on the extra torsion splitting.

All matrices on the right of (\ref{rightsample}) have joint size bounds, by Lemmas \ref{right} and \ref{both}. Products cost the sum of the local log bounds and, at infinity, at most $\log n$ more. The masks have integral entries of absolute value at most one. The degree is unchanged. This calculation never charges the joint size of the uncorrected $\mathsf{D}_\lambda$. The correction is already defined over the number field. The rank count is per sample. After a complex embedding the bound on the complete operator follows from joint size, while the reference off the tubes has the holomorphic bound of Lemma \ref{both}. On the tubes one can choose the zero reference and charge their fraction once more. This is exactly the form required in Proposition \ref{compressed}.
\end{proof}

\subsection{The final comparison}
\begin{proof}[Conclusion of the proof of the proposed theorem]
Let the relation in Section~\ref{sec:hyper} hold at the true tuple. Use Proposition~\ref{condition} and the chain of Section~\ref{build} with corrected shifts $A_\lambda$. This original chain $\cT$ and its distinguished relative estimate are fixed. At each $v$ over $v_0$ make the following polynomial sample chain $\cT_v(a)$ in the original basis.
\begin{enumerate}
\item Replace each shift by (\ref{rightsample}). Use the mask at $v$ and the global $\Pi$ for all nodes.
\item In the two signs of the actual algebraic coupling replace $e^{\otimes k}$ only in full contractions by $\mathsf D^{\rm full}_a$ from (\ref{correct}). Use the same tuple at every occurrence. Leave finite projectors and all proper terms unchanged. No complex comparison matrix enters the algebraic coupling.
\item Freeze endpoint maps, weights and the station repairs of the distinguished chain. The varying tensor does not enter the conditioning argument.
\end{enumerate}
By (\ref{correct}) both complete couplings at $a_p$ are exactly the originals, including after the finite Taylor cut. Evaluation is in the local field. Any fixed denominator of the correction is harmless even when divisible by $p$ since this identity is exact there. Only the shifts contribute to the following error.

In particular, each monomial in the tested product of \(T\) copies uses at most \(O_k(T(\nu+2))\) primitive factors along one path. If \(H_p=mR^{O(1)}\) bounds each complete factor in local log norm at the true tuple, its change is bounded by \(2^{-30P+O_k(T(\nu+2))H_p}\) by telescoping. At a finite place the number of paths costs no bits. This estimate uses the complete corrected shifts at the true tuple and the frozen station corrections, never the possibly larger size bound at interpolation nodes.

Write \(\cT_v(\Gamma_{\rm free})\) for the resulting polynomial chain in the \(d_{\rm pt}-1\) free variables. The operator error at the true tuple is \(\le 2^{-30P}\) by Lemma \ref{replace}. Complete local log norms there are \(mR^{O(1)}\) by closeness to the original operators. The path length and powering cost at most \(O_k(U^{21})mR^{O(1)}=o(P)\) bits. Hence
\[
  \left\|\cT^{\otimes T}-\cT_v(\Gamma_{{\rm free},p})^{\otimes T}\right\|_{v,\max}\le 2^{-P}.
\]
Interpolate \emph{after taking this power}. The coordinate degrees of the powered entries are \(PR^{O(1)}=m^{1+o(1)}\), even after all products. Using integer nodes from zero through the degree bound in each of \(d_{\rm pt}-1\) variables gives an exact linear combination of \(m^{O(1)}\) powers of individual sample chains. Their joint size is \(PR^{O(1)}\). The local Lagrange coefficients need no norm bound by Proposition \ref{trace}.

\paragraph{Local weights in this application.}
The consecutive grid actually gives $p$-integral interpolation weights. For degree bound $d'$ in one variable the cardinal polynomial at node $j$ equals
\[
 L_j(y)=\binom yj\binom{d'-y}{d'-j}.
\]
The formula follows by its values at $0,\ldots,d'$. Each binomial maps $\Z_p$ into $\Z_p$ by continuity and density of nonnegative integers. All entries of $a_p$ are in $\Z_p$ by Section~\ref{mark}. Products over coordinates consequently have the same integrality. Factorials in this formula are confined to the local weights, independently of the denominators of the polynomial samples. We use the number-field trace of Proposition~\ref{trace} only.

More explicitly, a bound \(D_{\rm pol}=PR^{O(1)}\) for each free degree gives \((1+D_{\rm pol})^{d_{\rm pt}-1}\) nodes. Its binary logarithm is \(O_{d,k}(\log m)=o(U)\). The degree includes the power \(T\). Each sample uses the same tuple in all \(T\) factors, so interpolation preserves the power format in Proposition \ref{trace}.

For the polynomial bound the two new couplings contribute degree $O(T_\partial)$ per occurrence. Their common coefficient denominator and integer-node sizes are bounded in Section~\ref{sec:chain}. Summing degrees and log bounds along at most $O_k(T(\nu+2))$ factors and adding the log path count gives $PR^{O(1)}$. In particular we need no discriminants or algebraic root choices. A single node defines identical copies across the tensor power. The lifts of Proposition~\ref{trace} can use the actual denominator ideal of this single-copy sample to the power $T$.

At a complex embedding relabel the whole chain by (\ref{relabel}). The new polynomials in the full contractions have rational coefficients. The embedding affects the algebraic grid, finite projectors and frozen arithmetic parameters in the usual way. By (\ref{generalh}) the comparison tensor at the node is precisely $h_a$ of (\ref{correct}). Its entries and the two comparison matrix norms are polynomially bounded. The same $W_*$ has dimension $s_*-1$, bounded basis height, and distance zero from this tensor. Proposition~\ref{condition} gives its index at every relabeling. Lemmas~\ref{both} and \ref{replace} and the coupling estimates provide all complete norm and localization bounds before choosing the compression accuracy. Thus Proposition~\ref{compressed} gives the models in the finite alternative of Proposition~\ref{trace}. The total receiving weight is
\[
 \sum_{v\mid v_0}\frac{[K_{N,v}:\Q_p]}{[K_N:\Q]}
   =\frac{[F_{v_0}:\Q_p]}{[F:\Q]}>0 ,
\]
eventually exceeding \(D^{-a_*}\). This contradicts the finite case of Proposition \ref{trace}. In this application the same distinguished array of Section \ref{build} retains its $2^{-U^{50}}$ relative error. The replacements just made enter only the auxiliary samples in the finite-place comparison. For either application Lemma \ref{eight} is invoked separately at one sufficiently large fixed $m$, after constructing the rounded trace. It requires no bound on the second power in terms of $N$ or $m$.
\end{proof}

\subsection{An alternative with one lift per receiving place}\label{onelift}
The application admits a second proof of the finite arithmetic step in Proposition~\ref{trace}. This version uses only the integral cardinal weights in Section~\ref{sec:finite}. It avoids a separate global multiplier for every sample. Keep the original $\xi$ and its prescribed bounds. Write $B_{vj}=\cT_{vj}^{\otimes T}$ for an already powered entry array and $H=\cT^{\otimes T}$. There is a joint denominator ideal $\mathfrak b$ for all $B_{vj}$ with
\[
 \log\mathcal N(\mathfrak b)\le PR^{O(1)},\qquad
 \max_{v\mid v_0,j}\llog\|B_{vj}\|_{v,\max}\le PR^{O(1)}.
\]
These are distinct requirements. For the first use the common integer denominator in Lemma~\ref{both}, the common denominators for the couplings and dyadic data, and the joint ideal for $\Pi,A_\lambda$. Take products up to the maximum number of occurrences along a powered path. The masks are integral and taking sums does not increase a common denominator. For the second use the same integer denominators directly at $p$ and the pointwise bounds of Lemma~\ref{right}. The node coordinates are integers. In particular the second estimate does not follow just by bounding the first.

Choose an integer $b$ with $b\log p=PR^{O(1)}$ and $b\log p$ at least $2P$ plus the displayed local log bound. For each $v,j$ choose the integer $0\le d_{vj}<p^b$ representing the cardinal weight $c_{vj}\in\Z_p$ modulo $p^b$. Put $S_v=\sum_j d_{vj}B_{vj}$. Then
\[
 \|H-S_v\|_{v,\max}\le \max(2^{-P},2^{-2P})=2^{-P}.
\]
Here replacing the coefficients takes place after interpolation, so no large integer node is introduced. Every $S_v$ has denominator bounded by $\mathfrak b$ and archimedean log norm $PR^{O(1)}$.

For each selected $v$ use one $\eta_v\in K$ congruent to $\xi$ at $v$ and to zero at all other finite places modulo $2^{Q_*}\mathfrak b$. The same coset argument as before bounds every archimedean log magnitude by $PR^{O(1)}$. At a selected $v$ the entry array inside the trace is
\[
 \xi H-\sum_w\eta_w S_w
 =\xi(H-S_v)+(\xi-\eta_v)S_v-\sum_{w\ne v}\eta_w S_w .
\]
The first term is integral by $|\xi|_v\le2^{P/3}$ and $p$ odd. The others belong to $2^{Q_*}\mathcal O_{K_v}$. At unselected places each term of the original difference belongs to the indicated ideal. Thus the trace belongs to $2^{Q_*}\Z$ entrywise. At infinity expand the individual powers inside each $S_v$ again, with scalar $\sigma(\eta_v)d_{vj}$. The same conjugate pairing, precision choice and Laurent rounding apply. In particular no compression estimate for a sum treated as a single power has been used.

\section{A direct proof for the strict regulator}\label{sec:direct}
We prove strict nondegeneracy without the polynomial correction of Section~\ref{sec:hyper} or the two-copy motion calculation. The following proof uses the marked charts and torsion labels of Sections~\ref{sec:marked}--\ref{sec:labels}, the tensor and height estimates of Sections~\ref{sec:obstruction}--\ref{sec:shifts}, the stopping argument of Section~\ref{sec:stop}.2 and the jet and row estimates of Sections~\ref{sec:finite}.1--\ref{sec:finite}.2. We supply the hyperplane and residual motion arguments here. The full differential tensor stays pure.

\begin{prop}\label{directprop}
For every independent rational tuple of length $r\ge1$ and every prime in the range of the proposed theorem,
\[
 S=z^\tr\adj(H)z=-\det\begin{pmatrix}H&z\\z^\tr&0\end{pmatrix}\ne0 .
\]
\end{prop}
\begin{proof}
For $r=1$ this is $z_1^2\ne0$ by injectivity of the logarithm on a finite-index subgroup. Let $r\ge2$. Keep the primary mark, but start afresh with $\epsilon=0$ for CM and $\epsilon=1$ otherwise. In the latter case append a single pure elliptic factor with zero mark. Put $s_E=r+\epsilon$, $d_{\rm pt}=1+2r+h_r$, $d=d_{\rm pt}+2\epsilon$ and take
\[
 (e,k)=
 \begin{cases}
   (e_0,4r)&\text{for CM},\\
   (e_0-e_{t,\circ},2r+2)&\text{otherwise}.
 \end{cases}
\]
Here $h_r=r(r+1)/2$ and $e_{t,\circ}$ is the additive tangent vector on the extra vector extension. Use the period matrix $C_0$ of Section~\ref{sec:labels} for this product. Choose the dimensions and scales in (\ref{scales}) and (\ref{dimensions}) anew. The pure slots in the local labels, character approximation and row estimates occur one factor at a time. Deleting a slot deletes its grid and exceptional sets.

\paragraph{Polynomial samples on the singular locus.}
Suppose \(S=0\). Order the points with a largest \(p\)-adic absolute value of \(q_i\) first. Put \(u=(q_i/q_1)_{i>1}\). The columns of
\[
 D_u=\begin{pmatrix}1&-u^\tr\\0&I\end{pmatrix}
\]
after the first give a basis for $\ker q^\tr$. The trailing block of \(D_u^\tr H^0 D_u\) is singular by (\ref{adjust}). Normalize a nonzero kernel vector of that block at a coordinate of largest absolute value. Permute the trailing indices to put that coordinate first, so the vector is \((1,\beta^\tr)^\tr\). Use this ordering already in the marking. Both \(u\) and \(\beta\) are integral at the true tuple.

Take free variables \(a,u,t,\alpha,l,\beta,C\), with \(a,\alpha\) scalars, \(u,l\) columns of length \(r-1\), \(t\) of length \(r\), \(\beta\) of length \(r-2\), and \(C\) symmetric of size \(r-2\). Define
\begin{equation}\label{strictatlas}
\begin{aligned}
 q&=a(1,u^\tr)^\tr,\qquad
 B_\beta=\begin{pmatrix}\beta^\tr C\beta&-\beta^\tr C\\-C\beta&C\end{pmatrix},\\
 H_{\rm s}&=D_u^{-\tr}
 \begin{pmatrix}\alpha&l^\tr\\l&B_\beta\end{pmatrix}D_u^{-1},\\
 g_{ij}&=(H_{\rm s})_{ij}+t_iq_j\quad(i\le j),\qquad
 \chi_j=t_j+1/s(R_j).
\end{aligned}
\end{equation}
Here \(D_u^{-\tr}=(D_u^{-1})^\tr\). In rank two the block \(B_\beta\) is the one by one zero matrix. The kernel equations determine its first column from \(C,\beta\) in every rank, so this includes the true data with \(H_{\rm s}=H^0\) and \(\chi_j=\zeta(q_j)\), even in higher corank. There are \(d_{\rm pt}-2\) variables. The lower block after conjugation is \(B_\beta+u l^\tr+l u^\tr+\alpha u u^\tr\), hence degree at most three suffices. The bordered determinant of \((H_{\rm s},q)\) vanishes identically, including at \(a=0\). There is no division at sample nodes. At the true tuple $\alpha,l,C$ are integral as entries of the transformed integral matrix.

\paragraph{A pure direction and its hyperplane.}
In this argument $\Omega$ and the increments are defined directly. Use the same oriented cycles in every copy and embedding. Let $\Omega$ have rows of periods of $\omega,\eta$ with $\det\Omega=\tau$ and first row $(\lambda,\lambda\vartheta)$. In CM, $\vartheta\in K_{\rm cm}$ since the rational span of the period lattice is one-dimensional over the CM field. Write $\ell_i=(q_i,t_i)^\tr$. The increments obtained by translating the arguments in (\ref{sampleb}) are
\[
 \begin{aligned}
 w_i&=\xi_i-n_0\ell_i\xi_0,\qquad
 v_{ij}=\xi_{ij}-\chi_j\xi_{zi}+q_j\xi_{ti}-n_0g_{ij}\xi_0,\\
 M_{\rm s}^{-1}\xi&=(\xi_0,(\Omega^{-1}w_i)_i,(v_{ij}/\tau)_{i\le j}).
 \end{aligned}
\]
Include $w_\circ=\xi_\circ$ when present. Both signs of (\ref{couple}) use the same specialization
\[
 (C,D_{\rm f})=(M_{\rm s},e^{\otimes k}),\qquad
 h_{\rm s}=(\tau M_{\rm s}^{-1}e)^{\otimes k}.
\]
The distinguished pair is $(C_0,e^{\otimes k})$. Only the comparison matrix varies. The actual algebraic couplings are identical at every node. In the full block the differential operator is the $k$-fold product of the derivatives in direction $e$, with one derivative in each register. Thus the proper and full contractions in (\ref{couple}) follow by the chain rule with no variable tensor coefficients. If present, the pure pair is $-\tau\Omega^{-1}(0,1)^\tr=(\lambda\vartheta,-\lambda)^\tr$ for both comparisons.

Write the frequency coordinates as \(X\), pairs \(P_i'=(v_i,w_i)^\tr\) and \(Z_{ij}\), including \(P_\circ'\) when present. Use \([u,v]\) for the two-column determinant. Set
\[
 M_{ij}=n_0 X Z_{ij}-[P_i',P_j']/2\quad(i\le j),\qquad
 A_i=\begin{cases}
 v_i+\vartheta w_i&\text{CM},\\
 [P_i',P_\circ']&\text{non-CM}.
 \end{cases}
\]
Reflect the upper entries to make \(M\) symmetric. At \(V_{\rm s}=\tau M_{\rm s}^{-1}e\), \(X=\tau,\ Z_{ij}=-n_0g_{ij}\), and the primary pairs are \(-n_0\tau\Omega^{-1}(q_i,t_i)^\tr\). Hence
\[
 [P_i',P_j']=n_0^2\tau(q_i t_j-q_j t_i),\qquad
 A_i=\begin{cases}-n_0(\tau/\lambda)q_i&\text{CM},\\ n_0\tau q_i&\text{non-CM}.\end{cases}
\]
For the latter equality take the determinant with \(-\tau\Omega^{-1}(0,1)^\tr\). Consequently
\[
 M=-n_0^2\tau\bigl(H_{\rm s}+(tq^\tr+qt^\tr)/2\bigr).
\]
The symmetric extra term restricts to zero on \(\ker q^\tr\). Thus
\[
 G=\det\begin{pmatrix}M&A\\A^\tr&0\end{pmatrix},\qquad
 L_*=\begin{cases}G\overline G&\text{CM},\\G&\text{non-CM}\end{cases}
\]
vanish at every sample, including \(q=0\). Conjugation acts only on coefficients. Each term of \(G\) uses \(r-1\) quadratics from \(M\) and two border entries of degree \(1+\epsilon\). Thus \(L_*\) is rational of degree \(k\). Set \(X=1,\ w_i=0,\ v_i=\delta_{1i}\) in the primary pairs and take \(P_\circ'=(0,1)^\tr\) when present. Choosing \(Z\) to give the trailing identity proves that \(L_*\) is nonzero.
Evaluation on pure powers identifies homogeneous forms with linear functionals on the invariant symmetric tensors, using orbit sums as basis. Thus $W_*=\ker L_*$ has dimension $s_*-1$ for $s_*=\binom{d+k-1}k$, and $h_{\rm s}\in(W_*)_\C$.

\paragraph{Residual motion with at most one pure copy.}
For large primes $\ell$ put $A_\ell=\mathcal O/\ell$ in CM and $A_\ell=\F_\ell$ otherwise. Over $F$ of Section~\ref{sec:labels} the torsion image is $A_\ell^\times$ on a free rank-one $A_\ell$-module in CM, and $\mathrm{GL}_2(\F_\ell)$ otherwise \cite[Theorems 3.1 and 3.3]{LT}. In CM all endomorphisms are defined over $F=K_{\rm cm}(i)$, so maximality in \cite[Definition 3.2]{LT} gives the full Cartan $(\mathcal O\otimes\Z_\ell)^\times$ for all sufficiently large $\ell$, which reduces onto $A_\ell^\times$. The points $R_i$ are independent over the endomorphism order modulo torsion. In CM subtract the complex conjugate of a relation in a basis $1,\alpha$ and use the isogeny $\alpha-\bar\alpha$ to eliminate the second coefficients. By finite generation their coefficient map $A_\ell^r\to E(F)/\ell E(F)$ is injective for large $\ell$.

Over $F(E[\ell])$ the simultaneous Kummer image in $E[\ell]^r$ is full. Indeed it is stable under the algebra generated by the torsion image, the order algebra in CM and the full matrix algebra otherwise. In CM a deficient component over a field factor gives a nonzero annihilating row over $A_\ell$. Otherwise the matrix units show the image is $\F_\ell^2\otimes U$ for some $U\subset\F_\ell^r$, with a nonzero scalar annihilating row if proper. The corresponding Kummer cocycle $c$ descends to the torsion image. Centrality of $2I$ gives $c(g)=(g-1)c(2I)$, contradicting the injection.

To track the toric coordinates, denote partial multiplication in the two arguments of $\cB$ by $[\ell]_1,[\ell]_2$. For $T,U\in E[\ell]$ and $x\in\cB(T,U)^\times$, the ratio $[\ell]_2x/[\ell]_1x$ is independent of $x$. Interchange gives bilinearity and symmetry of $\cB$ gives alternation for odd $\ell$. The pairing is perfect. With $U$ fixed the ratio $[\ell]_1x/[\ell]_2x$, now with variable first input, trivializes $[\ell]^*\cB_U$ and transforms by the inverse pairing under translation by $T$. If the character were trivial the section would descend, so the class $[O]-[-U]$ would be zero. For $\ell Q'=Q$ and $x$ over $(T,Q')$, the lift into $\cB_Q[\ell]$ is $[\ell]_2x/[\ell]_1x$. Indeed $[\ell]_1[\ell]_2x=([\ell]_1x)^\ell$, and partial products in the first argument give additivity. Changing $Q'$ by $U$ multiplies the lift by the pairing.

In additive coordinates write the pairing as $\langle\, ,\,\rangle$. The kernel over the torsion field acts by
\[
 (x,v,z')\longmapsto (x,v+n_0xu,z'+B_uv+xt'),\qquad
 (B_uv)_{ij}=\langle v_i,u_j\rangle\quad(i\le j).
\]
Here $u$ runs through the Kummer image, the mark projects to $n_0R_i$ and the extension classes are $R_j$. The pure pair, if present, stays fixed because we choose the zero division point over its zero mark. Commutators yield $n_0(B_uv-B_vu)$. Inputs in one slot give each diagonal with factor $2n_0$, and inputs in distinct slots isolate each upper off-diagonal with factor $\pm n_0$. Thus the normal unipotent $\ell$-group acts transitively on the primary and central coordinates at $x=1$ for each fixed pure pair. Each residual action occurs at level $N$ for $\ell\mid N$ by restriction, since reduction sends a numerator $a=\ell c+a_0$ and point $Y'$ to $a_0,[N/\ell]Y'-[c]\mathcal P_0$.

Put $W_0=\Sym^k V_\Q$ and $h=(\tau C_0^{-1}e)^{\otimes k}$. Suppose the saturated reduction of a proper rational $W\subset W_0$ close to containing $h$ is stable. Its nonzero annihilator in the dual of the symmetric invariants has a nonzero part fixed by the normal $\ell$-group, by orbit counting. This part is stable under the full image. On $x=1$ its forms depend only on the pure pair by transitivity. Since $\ell>k+1$, interpolation followed by homogenization puts these forms in
\[
 \bigoplus_{j=0}^k x^{k-j}\Sym^j((\F_\ell^2)^\vee)
\]
in the one-copy case, and in the span of $x^k$ in the zero-copy case. In the former, scalars separate degrees, diagonal matrices separate monomials, and the two elementary shears give all monomials of the same degree by coefficient extraction. The binomial coefficients involved are units. Hence a whole summand occurs.

For each available $j$ the monomial $x^{k-j}v_\circ^j$ takes the nonzero value $\tau^{k-j}(\lambda\vartheta)^j$ on $h$, with only $x^k$ needed in CM. Take a saturated basis realizing $B(W)$. Since there are only finitely many such functionals, if $\dist(h,W_\C)$ is sufficiently small then each is nonzero on some basis vector. Its value there is a nonzero integer of absolute value at most $B(W)$. Excluding $O_k(1+\log B(W))$ primes makes all these witnesses survive, contradicting the presence of any whole summand. This proves the moved-subspace estimate without a two-copy orbit calculation.

\paragraph{Conclusion.}
Apply the stopping and separation proof of Proposition~\ref{condition} with this estimate. Its remaining inputs are the first coordinate $\tau^k$, the complex shifts and the fixed dimensions just specified. It gives conditioned subgroups with the required index for every image and our $W_*$. Build the array as in Section~\ref{build}. Keep both couplings, all endpoints and station repairs fixed. Replace only the shifts by (\ref{rightsample}), composing the polynomial family of Lemmas~\ref{both} and \ref{replace} with (\ref{strictatlas}). The substitution has fixed rational coefficients and bounded degree. Thus the degree and joint log size bounds remain $PR^{O(1)}$ at polynomially bounded integer nodes. At the true parameters the local error is unchanged. The powered path costs $O_k(T(\nu+2))mR^{O(1)}=o(P)$ bits, leaving error at most $2^{-P}$.

Interpolate the powered entries on the consecutive integer grid in the $d_{\rm pt}-2$ variables, taking one more node than the coordinate degree in each. The local weights are products of univariate cardinal polynomials evaluated at the true parameters. All $T$ copies at a node have the same parameters. This gives $m^{O(1)}$ powers of single samples. At every complex embedding the relabeled comparison has the pure direction $h_{\rm s}\in(W_*)_\C$. Proposition~\ref{compressed} applies at arbitrary fixed precision exponent. The entries of $M_{\rm s}$ and its inverse are bounded by $m^{O(1)}$ by triangularity, and $W_*$ has fixed basis height and distance zero from $h_{\rm s}$. Use all receiving places above the selected place $v_0$ of $F$. The receiving weight $[F_{v_0}:\Q_p]/[F:\Q]$ is positive. The finite alternative of Proposition~\ref{trace} now gives the contradiction.
\end{proof}

\paragraph{Signed Selmer orders.}
In full positive rational rank \(r\), after tensoring by \(\Q_p\), the strict group in \cite[Definition 2.3.3]{Cas} is \(\ker z^\tr\). This follows from the local logarithm on an open subgroup. The choice of complementary differential changes the restricted form only by a nonzero scalar, since the other height is a logarithm square. Thus, if the proof is accepted, it would supply the strict-regulator hypothesis in \cite[Theorem A]{Cas} whenever \(a_p=0\) and \(p\) is odd and supersingular. Under its remaining hypotheses, including finiteness of the \(p\)-primary Tate--Shafarevich group, the minimum of the two signed orders would be \(r\). This does not determine either individual order in isolation. Nothing in this argument bounds the valuation of the restricted determinant or gives finiteness or residual vanishing of the Tate--Shafarevich group.

\newpage
\section{Scope of the proposed result}
\enlargethispage{10pt}
The argument uses no hypothesis on the analytic rank, the order of a Tate--Shafarevich group or a $p$-adic regulator. It concerns fixed rational points at one prime. It provides no bound for the valuation of a nonzero determinant, no uniform residual nonvanishing, and no assertion for arbitrary elliptic logarithms of algebraic points over number fields.

\par\medskip\noindent\textbf{Research coordination and use of AI.}\enspace
Stefan Larus Stefansson coordinated the investigation, tracked the arguments and directed attention to relevant literature. AI systems developed the mathematical arguments and carried out the computational experiments and proof audits. OpenAI Codex drafted the manuscript and wrote the Lean~checks. \mbox{Google Gemini} suggested the non-CM auxiliary construction used in the direct argument. The coordinator has not verified the proof. Independent human review is pending.

\par\medskip\noindent\textbf{Acknowledgements.}\enspace
The research coordinator gratefully acknowledges an anonymous friend whose generosity in providing access to Claude helped make this research possible.

\par\medskip\noindent\textbf{Scope of formal verification.}\enspace
The external qualitative obstruction is \cite{Rob}. In the accompanying Lean sources, \texttt{StrictWords.finiteAmplification} in \texttt{Linked.lean} derives the finite contradiction in Lemma~\ref{eight} from the stated hypotheses on a decomposition, including the price bound. The linked build uses the assembled tensor obstruction. The file \texttt{ArbitraryDimensions.lean} checks the interface for symbolic dimensions $d,k$. Other \mbox{checks} cover algebraic identities for the torsion section, changes of coordinates and the reuse of the common correction. The analytic estimates, arithmetic height bounds, Galois argument and construction and pricing of the compressed chains remain written proofs. The proposed theorem has no end-to-end formal verification.

\end{document}